\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Log-free quantum interactive compression, direct sum and the limits of local simulation},
 pdfauthor={Shiwei Chen},
 pdfsubject={Coherent simulation in finite two-party quantum communication}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\hs}{\mathrm{HS}}
\newcommand{\move}{\operatorname{move}}

\newcommand{\op}{\mathcal U}
\newcommand{\J}{\mathcal J}
\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon~#1}}
\newcommand{\zenodo}[1]{\href{https://zenodo.org/records/#1}{Zenodo~#1}}
\begin{document}

\title[Quantum interactive compression and direct sum]
 {Log-free quantum interactive compression,\\
  direct sum and the limits of local simulation}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 30, 2026}
\subjclass[2020]{68Q11, 68Q12, 81P45, 94A17}
\keywords{Quantum communication complexity, information cost, interactive compression,
 state redistribution, direct sum, conditional mutual information}

\begin{abstract}
A protocol of communication cost \(C\) and full quantum information
cost \(I\) on a fixed purification can be simulated coherently at
vector error \(\delta\) using \(O(\delta^{-2}(1+\sqrt{CI}))\) qubits.
A second construction costs \(O(L+\delta^{-1}\sqrt{CIL})\), where
\(L=\log_2(2+C+\delta^{-1})\). Both allow arbitrary interaction.
At fixed accuracy a positive information threshold permits zero
communication, giving cost \(O_\delta(\sqrt{CI})\).
For \(n\) independent instances with positive relaxed one-copy cost
\(Q\), we deduce a lower bound of order \(\max\{n,\sqrt n\,Q\}\)
at fixed error slack. Different tasks give a Euclidean norm bound.
Finally, a single qubit can carry \(O(4^{-m})\) conditional mutual
information while every local simulation has error
\(\Omega(m^{-7})\). This excludes every polynomial local threshold
for general quantum sources. Preserved classical inputs admit a
polynomial threshold.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Three questions about one execution}\label{sec:main}

Suppose that Alice and Bob know a protocol and a joint input law.
How many qubits must they exchange to reproduce the final state,
including its correlations with a reference? A second question asks
what one can save by solving many independent tasks together.
The link is an embedding that turns a block protocol into one with
small information cost on a single task. There is a difficulty at the
bottom of the scale. Even a bound with one extra qubit need not
distinguish a locally solvable task from a task that costs one qubit.
We will need a third question. When can communication be dispensed
with altogether?

\subsection{Model}
All registers, circuits and auxiliary entangled states used by a
protocol are finite. Uncharged local work and entanglement may be
arbitrarily large. A fixed schedule specifies successive message
registers \(W\) and their directions. There is no timing channel.
Purify local operations, retaining every environment. At a cut for
a transmission \(AW:B\to A:BW\), \(B\) is the entire receiving lab
immediately before receipt. With an inaccessible purifying reference
\(R\), define
\[
 C=\sum_W\log_2\dim W,\quad
 I=\sum_W I(W:R\mid B),\quad
 I(W:R\mid B)=H(W\mid B)-H(W\mid BR).
\]
Interchange lab names when appropriate. Entropies are in bits,
\(H(X\mid Y)=H(XY)-H(Y)\), and \(0\le I\le 2C\).
The initial workspace is a fixed pure pair independent of the input.
It is included in the prescribed evolution. The simulator may change
the schedule. Its cost is a worst-case cap. Its error is Hilbert
space norm from the prescribed final pure vector, including all
original work and \(R\), tensored with the added resources in their
initial state, up to fixed local identifications and blank pads.
A local simulation uses no messages. Half trace distance on any
output is bounded by this vector error, by the pure-state formula
and contraction under channels.

A classical law \(\mu\) has copied purification
\(\sum_{x,y}\sqrt{\mu(x,y)}\ket{x,y}\ket{x,y}_R\).
We call a protocol \emph{safe} when it preserves the local input labels
and uses them only as controls, starting with a common label-independent
workspace. The corresponding isometry acts on the whole promised
span. Set \(0<\delta\le1/2\) and \(L=\log_2(2+C+\delta^{-1})\).
Analytic logarithms written \(\ln\) are natural. Inner products are
linear in the second variable.

\begin{mainthm}[Coherent compression]\label{thm:compression}
On a fixed purification a protocol admits a simulation with vector
error at most \(\delta\) at either of the following costs,
with absolute constants,
\begin{align}
 &O\bigl(\min\{C,\ \delta^{-2}(1+\sqrt{CI})\}\bigr),\label{eq:logfree}\\
 &O\bigl(\min\{C,\ L+\delta^{-1}\sqrt{CIL}\}\bigr).\label{eq:firstpower}
\end{align}
At each fixed accuracy the cost is \(O_\delta(\sqrt{CI})\).
For a compact convex set of input densities one simulator works
on all their purifications with \(I\) replaced by its supremum
\(I_*\) for this same protocol. On the full product Hilbert space
the uniform cost is \(O(\min\{C,\delta^{-1}\sqrt{CI_*L}\})\).
The latter bound holds also at a fixed product density with its
actual \(I\). The inverse first power in the square-root term of
\eqref{eq:firstpower} cannot be reduced uniformly, even allowing
fixed polylogarithmic factors and an additive polylogarithm.
\end{mainthm}

\subsection{Tasks and errors}
For a finite relation on a nonempty promise in \(X\times Y\),
the two outputs are tested jointly. One output may be trivial.
Distributional error is failure probability under a specified joint
law, and worst-case error is the maximum over promised inputs.
For a bipartite channel on a fixed source, test the output and its
reference against the ideal channel on the purified source by half
trace distance. For a block, the marginal test retains the specified
coordinate's outputs and its own reference. The worst-case channel
test uses half the diamond norm of the difference.

Let \(0\le\epsilon<\epsilon+\alpha<1\), \(0<\alpha\le1/2\).
Write \(Q\) for the least cost at one-copy error \(\epsilon+\alpha\),
and \(D\) for the cost of a block protocol. These costs allow arbitrary
finite prior entanglement. For a Boolean function \(f\) with Bob as designated answerer we write
\(Q^*_\eta(f)\) for this entanglement-assisted one-copy cost at
worst-case error \(\eta\). Each schedule cost is the logarithm of a
positive integer, so a nonempty set of feasible costs has a minimum.

\begin{mainthm}[General direct sum]\label{thm:ds}
Suppose the expected fraction of failed coordinates is at most
\(\epsilon\) under \(\mu^{\otimes n}\) for any specified joint law
\(\mu\), or on every promised vector in the worst-case version.
Then in the corresponding one-copy model,
\begin{equation}\label{eq:ds}
 D\ge c_\alpha \max\{n\one_{\{Q>0\}},\sqrt n\,Q\}.
\end{equation}
This also holds for independent copies of a quantum source with
average marginal error at most \(\epsilon\), and for block channels
with half-diamond error at most \(\epsilon\) and one-copy cost measured
in the same norm. For worst-case classical inputs with unique answer
pairs and fixed \(0<\epsilon<1/2\), one may use one-copy error
\(\epsilon\) and a constant depending on \(\epsilon\).

For independent, possibly different fixed-source tasks with each
marginal error at most \(\epsilon\), let \(Q_i\) denote the respective
relaxed costs. Then
\begin{equation}\label{eq:hetero}
 D\ge c_\alpha\max\left\{\#\{i:Q_i>0\},
                       \left(\sum_i Q_i^2\right)^{1/2}\right\}.
\end{equation}
This includes different distributional relations and also holds for
different worst-case relations with individual guarantees.
\end{mainthm}

Within a coordinate the source can be correlated across the labs.
The constants are independent of the source, dimensions, promise,
number of messages and original error. The count in
\eqref{eq:hetero} requires a genuine zero-message theorem.

\begin{mainthm}[Local simulation and its obstruction]\label{thm:zero}
Let \(\tau(\delta)\) be the supremum of the thresholds \(t\) for
which every fixed-purification protocol with \(I\le t\) admits a
local simulation of vector error at most \(\delta\). For absolute
positive constants \(A,a\), at small \(\delta\),
\begin{equation}\label{eq:threshold}
 \exp\bigl(-A\delta^{-1}\sqrt{\ln(2/\delta)}\bigr)
 \ \le\ \tau(\delta)\ \le\ \exp(-a\delta^{-1/7}).
\end{equation}
The left side is a sufficient threshold throughout \(0<\delta\le1/2\).
On copied classical laws with safe protocols, a sufficient threshold is
\begin{equation}\label{eq:safe}
 c\,\delta^4/\ln^2(2/\delta).
\end{equation}
For every sufficiently large integer \(m\), a single transmitted
qubit has \(0<I\le C_7\,4^{-m}\), yet every local simulation has
vector error at least \(c_8 m^{-7}\). This remains true with different
independent pure ancillary pairs at entrance and ideal exit.
\end{mainthm}

\subsection{Relation to earlier work}\label{sec:context}
Braverman, Garg, Ko, Mao and Touchette
\cite[Problem~2.4 and Definition~3.5]{BGKMT} asked for distributional
simulation at the square-root scale up to logarithms. Their information
cost is \(I/2\). The fixed-accuracy statement of
Theorem~\ref{thm:compression} gives this scale without a logarithm.
We use their log-dimension communication convention
\cite[Definition~3.1]{BGKMT}.
Touchette's amortization theorem \cite[Theorem~2]{Tou} equates two
optimized costs. We simulate a prescribed execution. We use his
coordinate embedding \cite[Lemma~4]{Tou}, the two-task split of
\cite[Lemma~3.10]{BGKMT} and the flagged mixing of
\cite[Lemma~3.11]{BGKMT}. The later bounded-round
manuscript \cite{Withdrawn} was withdrawn. Desruisseaux, Ducharme,
Padda and Touchette \cite[Theorem~7]{DDPT} simulate tensor powers
on classical input sequences with variable length, type dependence
and round error terms.

Two preprints of the author dated December 21, 2026 delimit the
comparison. The modular-flow construction in
\cite[Corollary~2 and Lemmas~8--9]{ChenFlow} uses lattice-rounded
modular flows, strip contractivity, harmonic averaging and
fourth-root phase coding, retaining the original \(r\) directions
and giving reduced purified distance \(\delta\) at cost
\(O(r(1+I)\delta^{-2}\log_2(2+r/\delta))\). It can be preferable
for a few large messages. Its round-independent Theorem~4
concerns exact Boolean computation by pure memoryless protocols
or their finite public mixtures. In the present general model
the vector comparison includes all work and the added entanglement.
Neither cost bound accumulates a factor \(r\). The other preprint
\cite[Corollaries~2--3]{ChenDS} gives, for each fixed positive
fraction, a total Boolean function (with Bob answering) chosen
before the block length grows, with vanishing whole-vector error
on every input below that fraction of \(nQ^*_{1/3}\) (in the
prescribed-qubit convention, which is at most twice the present
cost since each wire splits into qubits) for all large \(n\).
Invoking \cite[Corollary~3]{ChenDS} at half the desired fraction
gives the same fixed-fraction conclusion in the present convention;
the two terms of \eqref{eq:ds} are compatible with it. The
repositories and deposits cited for each preprint describe the
same work.

Classical transcript simulation goes back in particular to
\cite[Theorems~2.1--2.2]{BBCR} and \cite[Corollary~2.2 and
Theorem~2.3]{BR}. Gao, Yao and Zhou \cite[Theorem~1.1]{GYZ}
obtain a near-linear information bound for public-coin simulation
in total variation. Measuring quantum messages can change the
target vector. Earlier quantum comparisons include a product-law,
initially unentangled many-round theorem \cite[Theorem~3]{JRSa},
one-round and simultaneous direct sums and a logarithmic comparison
with a product-distribution one-way benchmark
\cite[Theorem~1 and Corollary~3]{JRSb},
and an entanglement-assisted one-way relation bound with coefficient
\(\delta^9\) and a subtraction \cite[Theorem~4.1]{AJMSY}.
Yao and Zhou \cite[Theorem~1.3]{YZ} prove \(\Omega(kn/r)\) for
\(k\) disjointness instances of size \(n\) with at most \(r\)
messages and individual success at least \(2/3\) on every input.
The distributional separation in \cite[Theorem~1.1]{ATYY} explains
the importance of keeping the original \(C\) in the simulation bound.

\subsection{Proof organization}
Section~\ref{sec:strip} gives a contraction associated to every
interval. Two implementations of it serve different purposes.
Sections~\ref{sec:blocks}--\ref{sec:leaf} charge variable lengths
to comparison vectors, including the cost of specifying a call in
both directions. Sections~\ref{sec:clock}--\ref{sec:pulse} instead
pay for a common finite clock and use variable amplitudes to improve
the dependence on error. Sections~\ref{sec:round}--\ref{sec:classical}
give the positive local results. The example in
Section~\ref{sec:path} can be read independently.
Sections~\ref{sec:uniform}--\ref{sec:cons} turn the simulations
into uniform bounds, direct sums and further consequences.

\section{The analytic contraction of an interval}\label{sec:strip}

Discard dimension-one messages. Embed a \(d\)-dimensional message
in \(\lceil\log_2 d\rceil\) qubits and deliver them successively
without intervening receiver gates. The chain rule conditioned on
the earlier pieces preserves \(I\). The resulting number \(c\)
of wires is at most \(2C\). For \(c=0\) the protocol is local.
Preallocate local pads so that all the isometries extend to
unitaries and only transport changes ownership. Fixed local gates
can be included in adjacent intervals. We write \(\xi_j\) for the
successive ideal pure vectors.

For the moment assume the joint laboratory density is faithful.
For this purpose mix it initially with weight \(\eta>0\) of the
maximally mixed state on the whole padded space. Purify with
orthogonal reference flags. The original initial and terminal
vectors, embedded with the first flag, each move by
\(\sqrt{2-2\sqrt{1-\eta}}\). Full rank propagates through every
cut. All entropies converge at the fixed finite dimensions. The
argument on the perturbed vector uses only a specified pure input
at the labs and reference, with new resources independent of it.
Applying the resulting circuit to the original vector costs at most
twice the displayed change in error. Thus one can reserve error
slack and require \(c|I_\eta-I|\le1\). A different regularization
in Section~\ref{sec:clock} will give explicit frequency bounds.

\subsection{Wire factors}
On an \(AW:B\to A:BW\) wire use the ideal marginals to define
\[
 L(z)=(\rho_A^{\ii z}\otimes\one_W)\rho_{AW}^{-\ii z},
 \qquad R(z)=\rho_{BW}^{-\ii z}(\rho_B^{\ii z}\otimes\one_W).
\]
Here the local symbol \(L(z)\) denotes a gate. Use
\(R(z)\move L(z)\), or equivalently
\(\sum_i L_i(z)\otimes R_i(z)\) with
\(L_i=\bra i L,\ R_i=R\ket i\) in the wire basis. Reverse the
parties on reverse wires. For an interval \(E=[a,b]\) write
\(U_E(z)\) for the chronological product including local gates,
\(V_E(t)=U_E(t)\) and \(K_E(t)=U_E(t+\ii/4)\).
At real \(t\), \(V_E(t)\) is unitary and \(V_E(0)\xi_a=\xi_b\).

\begin{lemma}\label{lem:strip}
Every interval product and each local wire block contracts on
\(0\le\Im z\le1/2\). Write \(x=\xi_a,\ y=\xi_b\),
\(d_E=(\ln 2)I_E\) for the sum of the wire charges in nats, and
\(f(z)=\langle y,U_E(z)x\rangle\), \(u=1-\Re f\). Then
\begin{equation}\label{eq:strip}
 -\ii f'(0)=d_E,\quad
 u(t+\ii/4)\lesssim \ee^{2\pi|t|}d_E,\quad
 \int_\R\frac{u(t)}{\sinh^2(\pi t)}\dd t\lesssim d_E .
\end{equation}
Here and below \(\lesssim\) uses absolute constants unless a
parameter is indicated.
\end{lemma}
\begin{proof}
On the lower boundary \(\sum L_i^*L_i=\sum R_iR_i^*=\one\).
On the upper boundary
\[
 \sum L_i L_i^*=\rho_A^{\ii z}(\tr_W\rho_{AW})\rho_A^{-\ii\bar z}=\one,\quad
 \sum R_i^*R_i=\rho_B^{-\ii\bar z}(\tr_W\rho_{BW})\rho_B^{\ii z}=\one.
\]
In each case compose a column and a row, interchanging their roles
at the top. The three-lines theorem applies on unit vector pairs
since the entries are finite exponential sums bounded on this strip.
The same argument treats individual blocks. Differentiation at zero
cancels all other ideal gates in the matrix element. On side \(X\)
the contribution after multiplying by \(-\ii\) is
\(\tr\rho_X\ln\rho_X-\tr\rho_{XW}\ln\rho_{XW}\).
Purity gives \(H(W\mid A)+H(W\mid B)=I(W:R\mid B)\).

The map \(z\mapsto\exp(2\pi z)\) sends the strip to the upper
half-plane and \(\ii/4\) to \(\ii\). For the nonnegative harmonic
function \(u\), Harnack from \(\ii s\) to \(\ii/4\) costs
\(O(1/s)\) as \(s\downarrow0\), since the disk coordinate
\((w-\ii)/(w+\ii)\) at \(w=\ee^{2\pi\ii s}\) has modulus
\(1-\Theta(s)\). From the center to \(t+\ii/4\) the factor is
\(\ee^{2\pi|t|}\). Use \(u(\ii s)=sd_E+O(s^2)\).
The bottom Poisson density at \(\ii s\) is
\(\sin(2\pi s)/(\cosh(2\pi t)-\cos(2\pi s))\).
Discard the nonnegative top integral, divide by \(s\) and apply
Fatou's lemma. The limiting density off zero is
\(\pi/\sinh^2(\pi t)\).
\end{proof}

For any contraction \(O\), both
\(\|Ox-y\|^2,\|O^*y-x\|^2\) are at most
\(2(1-\Re\langle y,Ox\rangle)\), with equality for unitaries.
We shall use both orientations. Define
\[
 w(t)=2\sech(2\pi t),\qquad h(t)=\sqrt{w(t)},\qquad
 b(t)=2/\sinh(2\pi t).
\]
The probability density \(w\) is twice the harmonic measure
density on either boundary seen from the center.

\subsection{A second strip with opposite directions}
Fix real \(t\). Give Alice-to-Bob wires argument \(t+z\) and
Bob-to-Alice wires argument \(t+\ii/2-z\). Expanding every wire
in its basis gives \(T(z)=\sum_j A_j(z)\otimes B_j(z)\), indexed
by the whole history. At the center it equals \(K_E(t)\). On
the bottom the two bounds are
\(\sum A_j^*A_j,\sum B_jB_j^*\le\one\).
On the top they are \(\sum A_j A_j^*,\sum B_j^*B_j\le\one\).
Indeed in a column Gram sum the last wire first, using positive
congruence by each prefix. In a row Gram sum the first wire first.
Local unitaries cancel in these orders. This proves contraction of
\(T\) on both edges and throughout. By the Poisson formula
\begin{equation}\label{eq:poisson}
 K_E(t)=\tfrac12\int_\R w(s)\bigl(T(s)+T(\ii/2-s)\bigr)\dd s.
\end{equation}
For the second summand exchange lab roles. The proofs apply unchanged
to the rounded gates below with upper Gram inequalities.

\begin{lemma}[Real Fourier windows]\label{lem:fourier}
Let \(g_1,g_2\) be real on the line with \(L^2\)-norm one.
Use either compactly supported Fourier transforms or the
Gaussian convolutions of Section~\ref{sec:round}. For the bottom
history put
\[
 U_j=\widehat{g_1 A_j},\qquad V_j=\widehat{g_2 B_j^*},\qquad
 \widehat f(p)=(2\pi)^{-1/2}\int_\R \ee^{-\ii ps}f(s)\dd s.
\]
Then
\begin{align}
 \sum_j\int U_j\otimes V_j^*\dd p&=\int g_1(s)g_2(s)T(s)\dd s,
   \label{eq:cross}\\
 \sum_j\int U_j^*U_j\dd p,\quad\sum_j\int V_j^*V_j\dd p&\le\one,
   \nonumber\\
 \sum_j\int \ee^{-p}U_j U_j^*\dd p&\le\|g_1(\cdot+\ii/2)\|_2^2\one,
   \label{eq:rows}\\
 \sum_j\int \ee^p V_j V_j^*\dd p&\le\|g_2(\cdot-\ii/2)\|_2^2\one.
   \nonumber
\end{align}
\end{lemma}
\begin{proof}
Plancherel gives the cross and column estimates. Translate
\(g_1(z)A_j(z)\) up and \(g_2(z)B_j(\bar z)^*\) down by half
a unit. Their Fourier multipliers are \(\ee^{-p/2},\ee^{p/2}\)
respectively. For compact frequency support this is an \(L^2\)
identity term by term against the finite exponential sums.
For Gaussian convolutions the Gaussian tails justify contour
translation directly. Plancherel on output vectors and the top
Grams give \eqref{eq:rows}. Reality ensures that the boundary
product in \eqref{eq:cross} is precisely \(g_1g_2\).
\end{proof}

For later finite realizations project both families onto common
real orthonormal scalar modes in each bin
\(k\ln 2\le p<(k+1)\ln 2\). Retain finitely many bins and modes.
Convergence on each of finitely many matrix entries gives convergence
of the columns in norm and hence of the cross by Cauchy--Schwarz.
This works with spectators. Bessel preserves the column bounds
and gives row bounds with weights \(2^{-k},2^k\) at cost at most
a factor two. A finite probability mixture of histories can be
stacked with square roots of the probabilities on each side.

\section{Two finite realizations of a midpoint}\label{sec:blocks}

We specify the physical meaning of the approximations. At vertex
\(a\), let \(\iota_a\) append blank pads, a maximally entangled
selector \(\Phi\) and a paired level state \(\chi\). Let \(\Pi_a\)
project onto the specified pads and selector, leaving \emph{all}
levels and data open. The analogous notation applies at \(b\).
For an operator \(O:a\to b\) a unitary \(\op\) realizes its
projected block to error \(\nu\) when
\begin{equation}\label{eq:block}
 \|\Pi_b\op\iota_a-\iota_b O\|\le\nu,\qquad
 \|\Pi_a\op^*\iota_b-\iota_a O^*\|\le\nu .
\end{equation}
These are operator norms on the respective full data domains.
Only the inputs of these estimates specify the level state.
For example, moving half of a Bell pair with the reference and
no side information gives a midpoint equal to the move scaled
by \(2^{-1/2}\) on the ideal support. A unitary alone preserves
the norm of that vector.

\subsection{Shifts between paired levels}\label{sec:levels}
Write \(\Phi_D=D^{-1/2}\sum_{j=1}^D\ket{j,j}\).
On each side use a direct sum of levels \(l=0,\ldots,H-1\) of
dimensions \(2^l\), with
\(\chi=H^{-1/2}\sum_l\Phi_{2^l}\) on equal levels.
For a finite entry \(U,V\) of bin \(k\ge0\), let \(J_u\)
append the \(k\)-bit suffix \(u\), raising the level by \(k\)
and vanishing at overflow. Replace the two \emph{columns} by
\[
   a_u=U\otimes 2^{-k/2}J_u,\qquad b_u=V\otimes J_u^*.
\]
For negative \(k\) exchange the two suffix factors using \(|k|\).
For \(k\ge0\), \(J_u^*J_v=\one_{\{u=v\}}\one_{\{l<H-k\}}\)
and \(\sum_u J_uJ_u^*=\one_{\{l\ge k\}}\).
The input Grams therefore retain their bounds, and the row Grams
acquire multipliers \(2^{-k}\) and \(2^k\), with endpoint
projections. In \(\sum_u a_u\otimes b_u^*\) both sides append
the same suffix. Each new paired string has coefficient
\(2^{-(l+k)/2}\). The adjoint gives the normalized reverse shift.
For either orientation the difference from the uniform level vector
has norm \(\sqrt{|k|/H}\) when \(H>|k|\).
Summing \(\|U\|\|V\|\sqrt{|k|/H}\) over the finite list
\emph{before} adding suffixes proves the two open-level
approximations as \(H\) increases.

\subsection{Physical contraction blocks}\label{sec:physical}
For \(a_i:\mathcal A\to\mathcal A'\) and
\(b_i:\mathcal B'\to\mathcal B\) the cross is
\(\sum_i a_i\otimes b_i^*\). A contraction from Alice to her
output and a \(d\)-dimensional message can be used as encoder
and the adjoint of such a Bob column as decoder. Locally adjoin
the square-root defect \((\one-X^*X)^{1/2}\) in a separate
failure space for each contraction \(X\). Extend the isometries
to unitaries after padding. The encoder failure flag stays private
through decoding. Projecting both pads onto success gives the
desired composition. Flat shared selectors implement averages by
local control and compression onto the same flat pair. They can
also carry a matrix representation, in which case
\[
 \langle\Phi_D,(P\otimes Q)\Phi_D\rangle
       =D^{-1}\tr(P Q^{\mathsf T}).
\]
No selector label has to be sent.

Use an exchange of padded message registers for the transfer, with
a blank on the returning side on the prescribed input. For an active
exchange each side swaps its selected register into a fresh blank
slot. Exchange the slots on a fixed two-direction schedule and swap
into the vacated positions. Idle branches exchange blanks. Both
slots reset on arbitrary contents of the data registers. Reverse
the local gates with the same exchange for the inverse. Arbitrary
selector pairs, including mismatched indices, must still determine
unitaries. Use the same exchange in both orientations with all
local gates before and after selected locally. This costs
\(O(1+\log_2 d)\) qubits.

\begin{proposition}[One block at prescribed precision]\label{prop:cut}
For \(0<\nu\le1/2\), a midpoint \(K_E(t)\) has a realization
\eqref{eq:block} with message dimension \(d=O(\nu^{-10})\)
in each direction. A fixed finite collection can have a common
dimension, pads, selector and levels.
\end{proposition}
\begin{proof}
The branch of \(h=\sqrt{2\sech(2\pi z)}\) positive on the line
is holomorphic on \(|\Im z|<1/4\). On \(|\Im z|\le1/8\)
its modulus is \(O(\ee^{-\pi|\Re z|})\). Shifting to the lower
line for \(p>0\) and the upper for \(p<0\) gives
\(|\widehat h(p)|\lesssim\ee^{-|p|/8}\).
Restrict to \([-R,R]\) in frequency, invert and normalize to
obtain the real even \(h_R\). By Plancherel,
\[
 \|h-h_R\|_2\lesssim \ee^{-R/8},\quad
 \|h^2-h_R^2\|_1\le2\|h-h_R\|_2,\quad
 \|h_R(\cdot\pm\ii/2)\|_2^2\le\ee^R .
\]
Take \(R=8\ln(K/\nu)\) with \(K\) large. Changing the window on
each edge of \eqref{eq:poisson} costs at most \(\nu/4\) in norm.
Use Lemma~\ref{lem:fourier} with this single real window on both
columns, then finite modes to error \(\nu/4\).

Before the suffix construction fill any column defect \(D\)
with entries \(\ket0\bra j\sqrt D\) paired with zeros. Assign an
extreme bin to each family of added entries so its weighted row
sum costs at most one. After the shifts both row sums are bounded
by \(H_0=2\ee^R+1\). Both column Grams equal identity on interior
levels at distance at least the maximal absolute shift \(K_0\)
from both ends. Insert local interior projections on the two
column inputs, as parts of the physical contractions. On \(\chi\)
their combined additional error is at most
\(2\sqrt{2K_0/H}\) by contractivity and comparison with the
ideal translated output. More explicitly, subtract the unprojected
cross on the input outside the interior, then compare the remaining
output with the ideal one and restrict that ideal output as well.
The same argument applies to the adjoint. Take \(H\) large enough
that this and the shift errors together cost at most \(\nu/4\).

For the resulting columns before interior restriction, use a shared
table of independent uniform fourth roots of unity \(\omega_{ji}\).
Sketch by rows \(X_j=d^{-1/2}\sum_i\omega_{ji}a_i\) for \(1\le j\le d\)
and similarly \(Y_j\) for \(b_i\) with the same table. The mean
cross is the desired sum. For \(D_A=\sum_i a_i^*a_i\) the centered
second moment is
\begin{equation}\label{eq:fourth}
 \E(X^*X-D_A)^2
 =d^{-1}\sum_{i\ne j}a_i^*a_j a_j^*a_i
 \le (H_0/d)D_A .
\end{equation}
Indeed different rows center independently, and
\(\E\omega^2=0\) removes the same-order off-diagonal pairing.
Clip singular values at one. Since
\((s-1)_+^2\le(s^2-1)^2\), the mean squared change on any
unit interior input is at most \(H_0/d\), using \(D_Av=v\).
The other side has the same estimate. Cauchy--Schwarz applied
to the two cross differences costs at most \(2\sqrt{H_0/d}\)
between the interior projections. The uncut columns have mean
squared norm at most one on each unit vector, and clipping only
decreases it. This operator estimate covers the adjoint too.

Take the least power of two \(d\ge64H_0/\nu^2\). Average the
clipped contractions coherently over phase tables and the two
strip edges as in Section~\ref{sec:physical}. The last error is
at most \(\nu/4\). The bound on \(R\) gives the stated dimension.
For a finite list use joint padding, products of selectors and
independent level spaces, leaving unused factors unchanged. In
particular the error on a coherent direct sum of samples is the
maximum of the sample errors, by orthogonality of the control.
All selector dimensions here can be powers of two.
\end{proof}

\subsection{A series whose weighted cost is finite}
The next construction keeps the message dimension for each term
independent of its approximation precision. It uses the reduced
word representation of the free product of copies of \(\Z/2\Z\).
Finite matrices reproduce any prescribed finite set of its moments.

\begin{lemma}[Finite word moments]\label{lem:words}
Given a finite alphabet and \(M\ge2\), there are real symmetric
permutation matrices \(G_\gamma\) such that their normalized trace
on any word of length at most \(M\) is one if adjacent equal letters
can be canceled to the empty word, and zero otherwise.
\end{lemma}
\begin{proof}
On the ball of reduced words of length at most \(M\), prepend
\(\gamma\) and reduce when the result stays in the ball. Fix each
unmatched boundary point. This permutation is an involution. Every
nonempty reduced word of length at most \(M\) moves the empty point,
as all its suffixes stay in the ball. Use the left regular action
of the finite permutation group generated by these involutions.
Every nonidentity element then has trace zero.
\end{proof}

\begin{proposition}[Summable implementation]\label{prop:series}
For a fixed interval and sample, \(K_E(t)\) can be approximated
arbitrarily well by a finite sum of projected blocks with coefficients
\(a_\nu\), in both directions of \eqref{eq:block} with the adjoint
coefficients conjugated. If \(b_\nu\) is a prefix-free name length
within the given request and \(d_\nu\) the number of qubit slots,
then
\begin{equation}\label{eq:weight}
 \sum_\nu |a_\nu|(1+b_\nu+d_\nu)\lesssim 1 .
\end{equation}
The same holds for a probability average over \(t\), and for products
of a bounded number of such operators, with constants depending on
that number.
\end{proposition}
\begin{proof}
Split \(\widehat h\) into bands \(r\le|p|<r+1\), \(r\ge0\).
Let \(\alpha_r\) be the \(L^2\) norm in the band and \(h_r\)
the normalized inverse transform, omitting zero bands. The contour
estimate in Proposition~\ref{prop:cut} gives
\[
 \alpha_r\lesssim\ee^{-r/8},\quad
 \|h_r(\cdot\pm\ii/2)\|_2^2\le\ee^{r+1},\quad
 w=\sum_{r,s}\alpha_r\alpha_s h_r h_s .
\]
The last series converges absolutely in \(L^1\) by Cauchy--Schwarz,
and has the stated limit by \(L^2\) convergence. For each pair
apply Lemma~\ref{lem:fourier}, finite mode projection and the paired
shifts, without filling defects. The columns \(a_i,b_i\) have
column Grams bounded by one and row Grams bounded by
\(H_1=2\ee^{1+\max(r,s)}\). For an average over \(t\), first take
a finite probability approximation by truncating tails and using
continuity on compact sets. Stack the histories before projection.

Choose a power of two \(d\in[H_1,2H_1]\) and distinct letters
\((j,i)\). Put
\[
 X=d^{-1/2}\sum_{j=1}^d\sum_i\ket j\otimes a_i\otimes G_{ji},
 \qquad
 Y=d^{-1/2}\sum_{j=1}^d\sum_i\ket j\otimes b_i\otimes G_{ji}.
\]
The message coordinate is \(j\). Between a shared flat pair on
the representation spaces the cross before clipping equals
\(\sum_i a_i\otimes b_i^*\), by the degree-two trace identity.

To control clipping, first use the infinite space of reduced words.
Its generator is \(L_\gamma+L_\gamma^*\), where \(L_\gamma\)
prepends except when cancellation would occur, in which case it
is zero. The ranges of \(L_\gamma\) are orthogonal.
For \(C_{ji}=\ket j\otimes a_i/\sqrt d\),
\[
 \sum C_{ji}^*C_{ji}\le\one,\qquad
 \sum C_{ji}C_{ji}^*\le (H_1/d)\one .
\]
Thus the creation part has norm at most one, by summing the
squares on orthogonal ranges and using \(L_\gamma^*L_\gamma\le\one\).
Applying this to \(C_{ji}^*\) and taking the adjoint bounds the
annihilation part by \(\sqrt{H_1/d}\). The infinite operator has
norm at most two, as does its analogue for \(Y\).

On the finite representation let \(\tau\) be normalized auxiliary
trace. For \(M\ge2m\), expanding in ordered words gives
\[
 (\id\otimes\tau)((X^*X)^m)\le 4^m\one,
\]
since this is exactly the empty-word compression of the infinite
moment. No order of data matrices has been changed. If \(X'\)
clips singular values at four, then
\[
 (\id\otimes\tau)((X-X')^*(X-X'))\le 4^{2-2m}4^m\one
\]
by \((s-4)_+^2\le4^{2-2m}s^{2m}\). The same holds for \(Y'\).
On a unit data vector tensored with the flat pair each column
has norm at most one by its degree-two moment, also after clipping.
In the cross matrix element apply Cauchy--Schwarz first with
\(X-X'\) on the input and then with \(Y-Y'\) on the output.
The error is at most \(2\cdot4^{1-m/2}\), uniformly with spectators.
Thus increasing \(m\) suffices at fixed \(d\).

Dilate \(X'/4\) and \((Y'/4)^*\) as above. The coefficient restoring
the cross is 16. Unary band names, the strip edge and the exchange
cost \(O(1+r+s)\). Now
\(\sum_{r,s}16\alpha_r\alpha_s(1+r+s)<\infty\).
Finite truncation, mode projection, level height and moment order
can be chosen in succession. None of the history, level or word
indices is sent.

For a product use independent auxiliary factors. At each interface
swap the designated data locally into fresh slots and retain all
spent pads and selectors untouched. Their final success projections
commute back to that interface. Consequently the projected product
inserts the intermediate success projections, with levels open.
The adjoint gives the reverse product. Telescope on the ideal inputs
of successive factors, propagating earlier errors by contractions.
Lengths add under concatenation of prefix-free names and absolute
coefficients multiply. This proves \eqref{eq:weight} for products.
\end{proof}

\section{Signed identities and a distributed step}\label{sec:step}

At each vertex \(a\) choose an independent Hermitian contraction
\(M_a\) on the retained data including reference. For \(O:a\to b\)
and vectors \(q,p\) at the two ends write
\begin{equation}\label{eq:functional}
 \FF(O,q,p)=\Re\langle p,(M_b O-O M_a)q\rangle .
\end{equation}
Reversing the edge, taking \(O^*\) and interchanging \(q,p\)
negates this quantity. Inserting a fresh intermediate test gives
\begin{equation}\label{eq:split}
 \FF(O_2O_1,q,p)=\FF(O_1,q,O_2^*p)+\FF(O_2,O_1q,p).
\end{equation}
The two occurrences of the intermediate test cancel. These
functionals prescribe differences of reductions, so their vector
arguments need never be prepared by the parties.

\subsection{From differences of reductions to a unitary}
Give each vertex a public name in matching basis registers. One
party owns a private label distinguishing the incident ports there.
A loop has two ports. At a vertex the other party has no copy of
the port. All unused coordinates can be padded with zeros. We use
the following elementary matching fact repeatedly.

\begin{lemma}\label{lem:match}
For two lists of vectors with reduced matrices \(A,B\) after the
label is traced out, a unitary on the padded label alone can match
the two vectors of lists to squared distance at most \(\|A-B\|_1\).
\end{lemma}
\begin{proof}
By the polar decomposition of the overlap matrix of the two lists,
the least squared distance is
\(\tr(A+B)-2\|\sqrt A\sqrt B\|_1\), at most
\(\tr Z^2\) for \(Z=\sqrt A-\sqrt B\). Testing
\(A-B=\sqrt A Z+Z\sqrt B\) against \(\sgn Z\) gives
\(\tr|Z|(\sqrt A+\sqrt B)\ge\tr Z^2\) in the eigenbasis of \(Z\).
This also covers singular subnormalized reductions.
\end{proof}

\begin{lemma}[Execution by uniform slots]\label{lem:execute}
Suppose a finite sum of \(\FF(\op_e,q_e,p_e)\) with physical
unitaries differs from
\begin{equation}\label{eq:target}
 \langle y,M_{\rm out} y\rangle-\langle x,M_{\rm in} x\rangle
\end{equation}
by at most \(\varepsilon\) for every choice of independent tests
on the entire padded data. Here \(x,y\) are unit vectors with
Alice owning the endpoint labels. Suppose the paths implementing
both orientations of \(e\) have length at most \(\ell_e\) and a
simultaneous path step costs \(O(1)\) qubits. Put
\[
 W=\sum_e\ell_e\|q_e\|\|p_e\|.
\]
Then \(O(J)\) qubits suffice for vector error
\(2\sqrt{W/J}+\sqrt{J\varepsilon}\), for every positive integer \(J\).
\end{lemma}
\begin{proof}
Drop zero products. Rescale \(q,p\) reciprocally to equal norms.
For an edge \(a\to b\) with unitary \(\op\), use the arrays
\[
\begin{array}{c|cc}
 &\text{arrival}&\text{departure}\\ \hline
 a&(q-\op^*p)/2&(q+\op^*p)/2\\
 b&(\op q+p)/2&(\op q-p)/2 .
\end{array}
\]
Arrival minus departure in tested squares gives \eqref{eq:functional}.
Forward and inverse carry each departure to the opposite arrival.
The sum of departing squared norms is \(\|q\|\|p\|\) by the
parallelogram law. Subdivide each direction into its path, retaining
the transported vector at every intermediate position. These
positions require no mixing. The internal vector \(v\) consisting
of arrivals and intermediate vectors has \(\|v\|^2\le W\).

Add \(x\) to the arrivals and \(y\) to the departures with unused
endpoint entries zero. Testing with the independent signs of the
reduced discrepancies bounds the sum of their trace norms by
\(\varepsilon\). Lemma~\ref{lem:match} gives a direct sum of private
label unitaries with error at most \(\sqrt\varepsilon\). Matching
and then advancing one step takes \(x\oplus v\) within this error
of \(y\oplus v\).

Use the uniform-slot procedure of Belovs, Jeffery and Yolcu
\cite[Theorems~5.5 and 12.1]{BJY}. Alice distributes the external
input uniformly over \(J\) slots. At tick \(j\) expose only the
\(j\)-th pair and the shared internal space. In the comparison
insert \(v/\sqrt J\) initially and remove it at the end. Each
tick costs \(\sqrt{\varepsilon/J}\) in norm, and the two boundary
changes together cost at most \(2\sqrt{W/J}\). Alice decodes the
uniform output locally. The actual algorithm starts with zero
internal amplitude.
\end{proof}

\subsection{Reversible naming}\label{sec:names}
Here are sufficient conditions for the simultaneous step in
Lemma~\ref{lem:execute}. At each incident vertex give a communicated
port a nonempty prefix-free binary name. A vertex and a complete
name determine the directed edge, its whole circuit, the opposite
vertex and the opposite name. With name lengths \(l,l'\) and \(d\)
successive qubit positions, use
\begin{equation}\label{eq:length}
 \ell_e=O(1+l+l'+d)
\end{equation}
in either direction. Distinguish the two orientations and each
of dispatch, naming, circuit entry, execution, exit, reverse naming
and delivery, including for a circuit of length zero.

After dispatch both parties know the source vertex and a prefix
length initially zero. The owner retains the full name. On each
append the owner computes the next bit into a blank qubit, sends
it, has it copied by controlled addition into the next blank
prefix position, and receives it back for erasure using the full
name. Increment the two lengths locally. Prefix-freeness recognizes
completion on the prefix side. The other side compares the length
with the full name. Each can then recode its own information
injectively to the complete directed description, with a common
local program counter. Perform one scheduled exchange at a time,
including local gates between exchanges. At exit both recode to
the target name and vertex. Run the target naming steps in reverse,
decrementing the lengths before each removal. Only the new owner
retains the port at delivery. No mixing is performed during an
incomplete prefix.

There is a second rule for a bounded number of local types at a
vertex. For each such type the public endpoint change must be
invertible and the label owner the same at both ends. That owner
can permute a private parameter with its port and condition a local
gate on it. The other party performs only the fixed public action.
This costs a constant even for arbitrarily many parameter values.

For clarity, these paths can advance in a single coherent
superposition. Copy a rule from a fixed finite alphabet to both
sides, apply its reversible local updates and any scheduled exchange,
then erase the rule by recomputing it at the image. The position
kind specifies which party can supply the rule. At dispatch or
delivery use the private port. At a prefix use the full-name side
for any boundary bit. A positive source prefix identifies an
append, a shortened target prefix a removal. Empty start and
completed positions have separate kinds. Inside the circuit both
know the directed description and counter, hence also the predecessor.
At an external slot Alice can compute exposure before and after
the step. A constant-size rule can be added to both sides by
temporary copies sent out, returned and uncomputed. Reserve both
directions even on idle branches. The register exchange of
Section~\ref{sec:physical} works on arbitrary data contents.
Dispatch and delivery give a bijection from departures and
intermediate positions to arrivals and intermediate positions.
Unused local label spaces admit unitary extensions. Thus no global
position or variable-length instruction is broadcast at every tick.

\subsection{Cancellation on the complete data space}\label{sec:loops}
We next remove the projected tests in the use of
Proposition~\ref{prop:series}. Substitute the actual unitary and
the embedded arguments in \eqref{eq:functional}. Its projected
terms use \(M_j\) compressed by \(\iota_j\), up to an error
\(2\nu\|q\|\|p\|\) under \eqref{eq:block}. Its other two terms are
\[
 +\Re\langle(\one-\Pi_b)\op\iota_a q,M_b\iota_b p\rangle,\qquad
 -\Re\langle(\one-\Pi_a)\op^*\iota_b p,M_a\iota_a q\rangle .
\]
Each is of the form \(\pm\Re\langle v,Mu\rangle\) with \(u\)
clean and \(v\) in the failure space. For a product unitary
\(D\) fixing \(u\), a loop gives
\begin{equation}\label{eq:loop}
 \FF(D,u,p')=\Re\langle(\one-D^*)p',Mu\rangle .
\end{equation}
First split off failure of Alice's pad, then success there and
failure of Bob's pad. On each part reflect the failing pad and
take the oppositely signed half-vector as \(p'\).

On the remaining space the selector is orthogonal to \(\Phi_D\),
where here \(D\) denotes its dimension. The products
\(W_{ab}\otimes\overline{W}_{ab}\), with \(W_{ab}\) the cyclic
shift to power \(a\) times the diagonal clock to power \(b\),
represent \(\Z_D^2\). The phases cancel. In matrix coordinates the
joint fixed vectors commute with the shift and the simple-spectrum
clock, hence are scalar. This identifies the fixed line also in
composite dimension. In dimension one there is nothing left.

Draw independent uniform products \(D_j\) from this group. On
each nontrivial character \(\lambda\) the mean of
\(|1-\lambda(D_j)|^2\) is two and the maximum four. Thus the
probability of modulus at least one is at least \(1/3\).
Split \(v\) orthogonally by the first such \(j\) and on that part
invert \(\one-D_j^*\) with norm at most one, choosing the sign in
\eqref{eq:loop} for cancellation. All finitely many characters
are covered in finite time almost surely. The expected norm of
part \(j\) is at most \((2/3)^{(j-1)/2}\|v\|\), by the second
moment. Some finite table therefore satisfies
\[
 \sum_j(1+j)\|p'_j\|\lesssim\|v\| .
\]
Name the loop by the incident port, a type and end tag and a
unary index. Its total added charge is
\(O(\ell_e\|q\|\|p\|)\) for each original edge. All splittings
above concern comparison vectors. The only data operations are
the product unitaries. This permits unconditional port matching
on the full space. In particular it provides no constant-cost
arbitrary-precision measurement of a flat pair.

\section{The log-free simulation}\label{sec:leaf}

\subsection{A telescoping identity on the actual trajectory}
Pad the \(c\) wires with identity leaves to a power of two
\(N<2c\). At the root start with
\[
 \int_\R w(t)\FF(K_{[0,N]}(t),\xi_0,\xi_N)\dd t .
\]
At a split into consecutive children \(1,2\), write \(x,z,y\)
for the three ideal vectors in order. At the same \(t\) in
both children add
\begin{equation}\label{eq:siblings}
 \int_\R w(t)\bigl[
 \FF(K_1,x,z-K_2^*y)+\FF(K_2,z-K_1x,y)\bigr]\dd t .
\end{equation}
By \eqref{eq:split} this replaces the parent by the two child
terms. If \(r\) is either residual and \(E\) its own interval,
Lemma~\ref{lem:strip} gives
\begin{equation}\label{eq:firstmoment}
 \int w(t)(1+\ln(2+|t|))\|r(t)\|\dd t\lesssim\sqrt{d_E}.
\end{equation}
Indeed \(w(t)\lesssim\ee^{-2\pi|t|}\) and the residual is at
most a constant times \(\ee^{\pi|t|}\sqrt{d_E}\).

At a real leaf with \(V=V_E(t)\) add either form of the same
correction,
\begin{align}
 &\int_\R \FF\left(V,\frac{\ii b(t)}{h(t)}(V^*y-x),h(t)y\right)\dd t
 \label{eq:real}\\
 &\hspace{7mm}=\int_\R \FF\left(V,h(t)x,\frac{\ii b(t)}{h(t)}(y-Vx)\right)\dd t .
 \nonumber
\end{align}
In both forms the nonideal argument has integrated squared norm
\(O(d_E)\) by \eqref{eq:strip} and
\(b^2/w\le1/\sinh^2(\pi t)\). Write
\(Z(t)=\langle y,(M_bV-VM_a)x\rangle\) with \(a,b\) the vertices.
Both integrands are \(\Re(-\ii b(t)Z(t))\), since all diagonal
expectations of Hermitian matrices are real. On the other hand
\begin{equation}\label{eq:contour}
 \int_\R w(t)U_E(t+\ii/4)\dd t
    =V_E(0)+\ii\,\mathrm{pv}\!\int_\R b(t)V_E(t)\dd t .
\end{equation}
Indeed the translated kernel is \(2\ii/\sinh(2\pi z)\).
Subtract \(U_E(0)\) before moving the line down to remove the pole.
The vertical ends vanish exponentially. Restore the constant with
mass one on the upper line and zero principal value for the odd
kernel on the lower line. Thus \eqref{eq:real} leaves the endpoint
difference for this leaf, since \(V_E(0)x=y\). Summing gives
\eqref{eq:target} with \(x=\xi_0,\ y=\xi_N\). One may omit
the zero corrections on dummy leaves.

\subsection{Encoding an interval and its real parameter}
The root uses the average version of Proposition~\ref{prop:series}
and one fixed type, at bounded charge. Consider a child of length
\(k=2^s\) in \eqref{eq:siblings}. For \(K_E(t)-K_E(t')\)
telescope over its \(k\) wires. The prefix and suffix each have
\eqref{eq:weight}. At the changed wire Cauchy's estimate on a
circle of radius \(1/8\) bounds the derivative of each local
midpoint block by eight. Subtract the two factors successively
in each of the two basis terms. This gives at most four products
of local contractions with coefficients \(O(|t-t'|)\), realized
by private dilations. Thus the unweighted coefficient sum for
the difference is \(O(k|t-t'|)\), and the weighted sum is
\(O(k|t-t'|(1+\ln(2+k)))\), including the wire index.

Use \(n_j=\lfloor k2^jt\rfloor,\ t_j=n_j/(k2^j)\), \(j\ge0\).
Expand \(K_E(t)\) as \(K_E(t_0)\) plus the differences at
successive levels. Their absolute coefficient sums are
\(O(1)\) and \(O(2^{-j})\) for \(j\ge1\). On each cell of
level \(j\) the operator term is constant. Integrate the residual
against \(w\) over that cell into its vector argument, by real
linearity. A scalar coefficient can be placed in the first vector
or conjugated in the second. At either end use unary \(s,j\),
the adjacent direction, child type, signed cell index, any wire
index and the band codes. At a vertex there are at most two
incident intervals of a given size, and the sibling is determined.
Encoding the binary length of an integer in unary and then its
digits gives length \(O(1+\ln(2+|n_j|))\).
Both names and circuit together therefore charge at most
\begin{align}
 &O\left(\sum_{j\ge0}2^{-j}\int w(t)\|r(t)\|
       (1+j+\ln(2+k)+\ln(2+|t|))\dd t\right)
 \nonumber\\
 &\hspace{24mm}=O\bigl((1+\ln(2+k))\sqrt{d_{\rm sibling}}\bigr)
 \label{eq:dyadiccharge}
\end{align}
by \eqref{eq:firstmoment}. This is summable also before truncation
in the signed cell number. There is no precision field common
to all names.

\subsection{Two changes of label owner}
The fine samples on a real wire require different treatment.
Keep the main time vertices owned by Alice. For a Bob sender
use the second form in \eqref{eq:real}. For a Bob receiver
use the first form, reverse the edge and negate the new residual.
In either case the query now has form
\[
 O(t)=A(t)\move_{B\to A}B(t),\qquad q(t)=h(t)\xi,\qquad
 \int\|p(t)\|^2\dd t\lesssim d_E,
\]
where \(\xi\) is the ideal vector at the end holding the wire
at Bob. Fixed local gates on the side without the wire commute
across the move. Insert an identity from the Alice-owned main
vertex to a new Bob-owned vertex, then the Bob gate to a second
Bob-owned vertex, then the bare move to a new Alice-owned vertex,
then the Alice gate to the final main vertex. Apply
\eqref{eq:split} with independent tests. Forward propagate \(q\)
and backward propagate \(p\) to give the arguments of each piece.
The two local gates keep the sample entirely at the owner. Their
charge is \(O(\sqrt{d_E})\) by Cauchy--Schwarz and the local rule
of Section~\ref{sec:names}.

At the two edges changing owner the first vectors are respectively
\(H(t)=h(t)\xi\) and \(H(t)=h(t)B(t)\xi\). We claim
\begin{equation}\label{eq:derivative}
 \|H(t)\|=h(t),\qquad \int\|H'(t)\|^2\dd t\lesssim1 .
\end{equation}
Up to fixed gates the nonconstant factor is
\(Q^{\pm\ii t}P^{\mp\ii t}\), with \(P=\rho_{BW}\) and
\(Q=\rho_B\otimes\one_W\). This holds also for the inverse receiver
gate. The marginal entering these powers is \(P\). Removing the
outside unitary and commuting the inner power through \(P\) under
the trace gives squared derivative norm
\[
 \tr P(\ln Q-\ln P)^2
 =\sum_{i,j}p_i|\langle i|j\rangle|^2\ln^2(p_i/q_j)
\]
in their separate spectral bases. In this probability law the
expectations of the ratio and its reciprocal are respectively
\(\tr P^2Q^{-1}\le2\) and \(\tr Q=2\).
Indeed pinching the wire gives \(P\le2\diag_W P\le2Q\), whence
\(Q^{-1}\le2P^{-1}\). Now \(\ln^2 x\lesssim x+x^{-1}\) and
\(|h'|\le\pi h\) give \eqref{eq:derivative}. Only a derivative on
the given state was used here.

Write \(S\) for either fixed edge and \(P'(t)\) for its second
argument. In a common real orthonormal basis of the sample variable,
Parseval gives, for every pair of endpoint tests,
\begin{equation}\label{eq:parseval}
 \int\FF(S,H(t),P'(t))\dd t=\sum_a\FF(S,H_a,P'_a).
\end{equation}
Use the orthogonal differences of the nested step spaces on
\([-j,j]\) of mesh \(2^{-j}\), extended by zero, \(j\ge1\),
starting at the zero space. The \(L^2\) error of projecting \(H\)
is \(O(2^{-j})\). Indeed the tail has norm \(O(\ee^{-\pi j})\),
and on a cell of length \(a\) integrating the derivative between
points and applying Cauchy--Schwarz bounds squared error by
\(a^2\int_{\rm cell}\|H'\|^2\). The same estimate holds for
midpoint sampling. Thus each new layer has norm \(O(2^{-j})\),
adjusting the first constant. Its dimension is at most \(2j2^j\),
so both endpoints need \(O(1+j)\) bits to identify a coordinate.
Cauchy--Schwarz within layers charges at most
\[
 O\left(\sum_{j\ge1}(1+j)2^{-j}\|P'\|_{L^2}\right)
        =O(\sqrt{d_E}).
\]
The communicated port names a basis index. At the adjacent local
gate the port uses the sample itself. These give the same tested
reductions after the private label is traced out by
\eqref{eq:parseval}.

For a finite realization, sample the local pieces and both vectors
on one finest mesh \(2^{-J_0}\) in \([-J_0,J_0]\), putting square
roots of the cell masses into the arguments. Parseval on this
finite grid is exact. The \(O(2^{-J_0})\) sampling error for \(H\)
preserves every coarser bound. At fixed faithful data the removable
residual in \eqref{eq:real} is continuous at zero and has exponential
tails by unitarity. Thus norms and all tested entries converge,
with arbitrary additive slack allowed. The incident leaf, its
direction and the stage take a bounded number of choices at each
main or new vertex.

\subsection{Proof of \eqref{eq:logfree}}
Truncate the summable lists first, then choose the finite block
errors and finally the loop tables of Section~\ref{sec:loops}.
Use the product of all required resources as one common embedding.
On the original finite spaces entrywise convergence of the
functionals is uniform on the test balls. On the enlarged spaces
the two block norm estimates and loop identities bound the error
directly for every test, with no factor for the selector dimension.
The real gates preserve the clean embeddings exactly. No projection
onto \(\chi\) is needed.

At any fixed size \(k=2^s\) the siblings charged in
\eqref{eq:dyadiccharge} partition the wires up to padding. Hence
the sum of their square roots of charges is at most
\(\sqrt{(N/k)(\ln2)I}\). The real leaves sum to \(O(\sqrt{cI})\).
With a fixed small allowance for all approximation slacks,
\[
 W\lesssim 1+\sqrt{cI}+\sqrt{NI}\sum_{s\ge0}(1+s)2^{-s/2}
   \lesssim 1+\sqrt{CI}.
\]
For \(c=1\) there is no split. In Lemma~\ref{lem:execute} choose
\(J\) of order \(\delta^{-2}(1+\sqrt{CI})\) with a sufficiently
large constant, then make the functional error a sufficiently small
multiple of \(\delta^2/J\). This order works because the bound on
\(W\) is uniform in the finite precisions. The faithful perturbation
costs arbitrarily little error and adds at most an absolute constant
inside the estimate for \(W\). Taking the cheaper of the simulation
and the original protocol proves \eqref{eq:logfree}.

\section{A finite clock for the inverse first power}\label{sec:clock}

We now prove \eqref{eq:firstpower} independently of the uniform-slot
estimate. Group the \(c\) qubits into \(m=\lceil c/b_0\rceil\)
consecutive leaves of at most \(b_0=\lceil L\rceil\) qubits.
Keep the cut states at qubit resolution. The grouped endpoints are
numbered \(0,\ldots,m\). A real leaf at a specified sample costs
\(O(b_0)\) qubits even with direction changes, by consecutive
padded exchanges. The clock and the other labels in this construction
will have logarithmic transmission cost.

\subsection{Spectral rounding and an initial packet}
Let \(S=S_0+\lceil c+\delta^{-1}\rceil\) with a large absolute
integer \(S_0\), and put
\[
 \lambda=S^{-64},\qquad N=S^{256},\qquad \zeta=S^{-50}.
\]
On side \(X\) at a qubit cut let
\[
 \sigma=(1-\lambda)\rho_{XW}+\lambda\one/\dim(XW),\qquad
 E=(1-\lambda)\sigma+\lambda\sigma_X\otimes\one_W/2 .
\]
Round \(E\) down and \(\sigma_X\) up spectrally to
\(\exp(\lambda\Z)\), giving \(D_{XW},D_X\). Then
\begin{align*}
 \tr_W D_{XW}&\le D_X,\qquad
 D_{XW}\ge \lambda\ee^{-2\lambda}D_X\otimes\one_W/2,\\
 D_{XW}&\ge\ee^{-\lambda}(1-\lambda)^2\rho_{XW}.
\end{align*}
Use these matrices in the wire factors of Section~\ref{sec:strip},
writing \(U_{ab}\) for the resulting interval product. They have
the same ideal gates at zero. The strip proof still works. At height
\(-1/2\) each local factor has norm at most
\((2\ee^{2\lambda}/\lambda)^{1/2}\) by the lower comparison.
Three-lines therefore gives
\[
 \|U_{ab}(t+\ii y)\|\le
 (2\ee^{2\lambda}/\lambda)^{2c|y|},\qquad -1/2\le y\le0 .
\]
In particular Cauchy on circles of radius \(S^{-4}\) gives real
derivative bounds \(O(S^4),O(S^8)\) at orders one and two.
The derivative of the ideal matrix element at zero after multiplying
by \(-\ii\) is between zero and \(d_{[a,b]}+O(c\lambda)\).
For the upper bound use on each side
\[
 \tr\rho_X\ln D_X-\tr\rho_{XW}\ln D_{XW}
 \le(\ln2)H(W\mid X)+2\lambda-2\ln(1-\lambda).
\]
This follows from \(D_X\le\ee^\lambda\sigma_X\), positivity of
relative entropy against \(\sigma_X\), and operator monotonicity
of \(\ln\) in the joint lower bound, taking a support limit.
Nonnegativity follows from contraction just above zero.

On the circle of period \(2\pi/\lambda\) with normalized measure,
write
\[
 w_N(t)=N^{-1/2}\sum_{k=0}^{N-1}\ee^{\ii k\lambda t},\qquad
 u_j(t)=w_N(t)U_{0j}(t)\xi_0,\qquad P=-\ii\partial_t .
\]
The frequencies are \(p=k\lambda\). For expectations in \(u_j\)
write \(\langle\cdot\rangle_j\). We have
\begin{equation}\label{eq:packet}
 \|u_j-w_N\xi_j\|\le S^{-85},\qquad
 \Delta=\langle P\rangle_m-\langle P\rangle_0
      \le(\ln2)I+\zeta .
\end{equation}
Indeed on the centered period
\(|w_N(t)|^2\le\min(N,\pi^2/(N\lambda^2t^2))\), so its first
absolute moment is \(O(\ln N/(N\lambda))\). The squared vector
change is bounded by \(2\|U'\|_\infty |t|\) before averaging.
In the mean frequency difference the differentiated packet terms
cancel by unitarity. The remaining integrand with the packet weight
removed is \(-\ii\langle U(t)\xi_0,U'(t)\xi_0\rangle\) for the
whole interval. Its derivative is \(O(S^8)\). The averaging errors
are respectively \(O(S^{-188}\ln S)\) in squared norm and
\(O(S^{-184}\ln S)\) in mean, with \(O(c\lambda)\) added to the
latter for rounding. We prove nonnegativity of each increment next.

\subsection{A list with normalized first arguments}
On an interval \([a,b]\) write \(V,K\) for multiplication by
\(U_{ab}(t), U_{ab}(t+\ii/4)\). For real \(s\) define
\[
 D_s=\ee^{(s-P)/4},\quad F_s=(1+D_s^4)^{-1},\quad
 B_s=D_s F_s,\quad G_s=D_s^2 F_s.
\]
In calculations at fixed \(s\) drop its subscript. Everything
involving powers of \(D\) is evaluated on finite Fourier sums.
Conjugating each frequency shift gives \(K=DVD^{-1}\) and
\(\|D^2VD^{-2}\|\le1\) by the top edge. Put
\[
 e=Fu_b-VFu_a,\qquad r=Bu_b-KBu_a,\qquad
 \ell=Bu_a-K^*Bu_b .
\]
Since \(u_b=Vu_a\), expansion gives
\begin{align*}
 \|e\|^2+\|D^2e\|^2
 &=\langle F\rangle_b-2\langle F\rangle_a+
        \|VFu_a\|^2+\|D^2VFu_a\|^2\\
 &\le\langle F\rangle_b-\langle F\rangle_a .
\end{align*}
The integral in \(\dd s\) of the difference of two translated
logistic profiles is the difference of their frequencies. The
integral on the right is therefore
\(\Delta_{ab}=\langle P\rangle_b-\langle P\rangle_a\ge0\).
Since \(r=De\) and \(2D^2\le1+D^4\),
\[
 \int\|e\|^2\dd s\le\Delta_{ab},\qquad
 \int\|r\|^2\dd s,\ \int\|\ell\|^2\dd s\le\Delta_{ab}/2 .
\]
For the last bound reverse the roles, using \(V^*,D^{-1},1-F\)
and the adjoint top contraction. This first bounds the residual
with \(D^3F\) in place of \(B\). The new profile as a function
of \(s-p\) is the reflection of the real profile of \(B\).
In the sum of translates with vector coefficients
\(\Pi_p u_a-K^*\Pi_p u_b\), where \(\Pi_p\) are frequency
projections, reflection of this scalar profile preserves its
Fourier modulus. Plancherel gives the assertion.

Use measure \(\dd s/\pi\) for vector lists from now on. Tests
act on the retained data and reference, independently at each
time, and as identity on the clock and \(s\). Put
\[
 H_j^B=\sqrt2 Bu_j,\qquad H_j^G=\sqrt\pi Gu_j,\qquad
 \rho_j(M)=\langle u_j,M_j u_j\rangle .
\]
The integrals of \(B_s(p)^2,G_s(p)^2\) in \(\dd s\) are
\(\pi/2,1\), by \(x=\ee^{s-p}\). Thus either vector has norm one
and tested square \(\rho_j\). Write \(\J=2\FF\) with the
integrations understood.

\begin{lemma}\label{lem:list}
For each nonempty interval the difference \(\rho_b-\rho_a\)
is a sum of signed edge functionals. Its root is
\(\J(K,H_a^B,H_b^B/2)\). Each other entry can be oriented as
\(\J(O_e,H,P'_e)\), where \(H\) is a normalized \(B\) or \(G\)
vector at the first end. There are positive weights \(w_e\)
on the nonroots with sum one and
\begin{equation}\label{eq:listweight}
 \sum_{\rm nonroot}\|P'_e\|^2/w_e\lesssim m\Delta .
\end{equation}
Each \(w_e\) is at least a constant times \(1/m\).
\end{lemma}
\begin{proof}
Split a balanced tree at the grouped endpoints. At \(a<z<b\)
add
\(\J(K_{az},Bu_a,\ell_{zb})+\J(K_{zb},r_{az},Bu_b)\).
As in \eqref{eq:split} this leaves the two child roots.
At a leaf add \(\J(V,V^*e,Gu_b)\).
Using \(KB=DVF,\ K^*B=D^{-1}V^*G\), and
\(Fu_a+V^*e=V^*Fu_b\), the leaf expression becomes
\[
 2\Re\langle Gu_b,(M_b-VM_aV^*)Fu_b\rangle .
\]
For any frequencies \(p,q\), put \(a'=\ee^{-p/2},b'=\ee^{-q/2}\).
With \(z=\ee^{s/2}\), partial fractions give
\begin{align*}
 \int_\R (G_s(p)F_s(q)+F_s(p)G_s(q))\dd s
 &=2(a'+b')\int_0^\infty
       \frac{\dd z}{(1+a'^2z^2)(1+b'^2z^2)}=\pi .
\end{align*}
This includes equality of frequencies by continuity. Hermitian
symmetrization thus yields \(\rho_b-\rho_a\) even for terms
mixing frequencies. Summing leaves cancels the internal tests.

Reverse edges with a minus sign as needed and move normalization
constants to the other argument. At depth \(d\) there are
\(O(2^d)\) corrections and their total squared residual norm is
\(O(\Delta)\), by disjointness and the integral estimates. Include
each leaf correction at its leaf depth. Normalize the weights
\(2^{-d/2}\). Their sum before normalization is \(O(\sqrt m)\)
and the depth is at most \(\lceil\log_2 m\rceil\). Summing
\(O(\sqrt m\,2^{d/2}\Delta)\) proves \eqref{eq:listweight},
including the single-leaf case.
\end{proof}

\subsection{Finite accuracy and physical calls}\label{sec:finite}
We record quantitative truncations since a clock with unbounded
name length would invalidate the cost. Use a common grid of mesh
at most \(S^{-600}\) (take equal cells with the least sufficient
integer count) on \([-4N\lambda,4N\lambda]\), retaining frequencies
\(|k|\le2N\) for truncated vectors and placing them in a cyclic
clock of size \(16N\). Include the square roots of the grid
masses in the entries. Use the whole cyclic clock during each
call and its inverse.

Here are details of the error bounds. With \(a_0=S^{-4}/2\),
each whole interval multiplier \(V,K\) and its reflected adjoint
has Fourier coefficients bounded in norm by
\(O(\ee^{-2a_0\lambda|k|})\) by shifting the contour. Thus the
absolute sum with weight \(\ee^{a_0\lambda|k|}\) is \(O(S^{68})\).
Each displayed vector uses only a bounded number of whole
multipliers, diagonal profiles of norm at most one and the initial
packet. The weighted coefficient sum is at most a fixed polynomial
in \(S\) times \(\ee^{a_0\lambda N}\). Truncating at \(2N\)
therefore costs a polynomial times \(\ee^{-a_0\lambda N}\),
where \(a_0\lambda N=S^{188}/2\). Equivalently any path in
frequency that exits this range has total absolute shift at least
\(N\), with the same estimate. For short shifts there is no
wraparound on the \(16N\) clock. Longer shifts are bounded by
their absolute sums even after periodization. Multiplication
on the cyclic clock is implemented by Fourier transform and
the \(16N\) equally spaced time samples.

For the \(s\)-tails use the bound
\(O(\ee^{-a_0|s|+a_0|p|})\) on \(B,G\) and on \(F\) for positive
\(s\), replacing \(F\) by \(F-1\) on the negative tail of \(e\)
by \(u_b=Vu_a\). The weighted estimate gives superpolynomially
small integrated tails. On the retained interval the unscaled
vectors and their first \(s\)-derivatives have bounded norms,
since the profiles and their derivatives are bounded and the
multipliers contract. The interval length \(8S^{192}\) times the
mesh is \(O(S^{-408})\). This permits errors below \(S^{-250}\)
in the functional identities, squared norms and residual estimates
before weights, even over \(O(m^2)\) entries. All estimates are
uniform for the test balls. Use the same truncated \(u_j\)
throughout, including at external ports. The profile isometries
and \eqref{eq:packet} show that \(H_j^B,H_j^G\) differ from
normalized label states tensored with \(\xi_j\) by \(O(S^{-85})\).
Alice can prepare the label states by applying the corresponding
profiles to \(w_N\) and normalizing the resulting known vectors.

For each clock sample use Proposition~\ref{prop:cut} at
\(\nu=S^{-200}\), so dimension \(O(S^{2000})\) suffices.
The estimates in both directions hold in direct sum and after
the clock transform. For a midpoint from \(a\) to \(b\), in either
orientation, the residual bounds now give
\begin{equation}\label{eq:projected}
 \|\Pi_b\op H_a^B-H_b^B\|\lesssim \sqrt{I+\zeta}.
\end{equation}
Here and below embeddings are implicit. The projection is essential.
Real leaves use their actual unitaries, with the same clock.
The clock is among Alice's labels. A sample can be copied to
Bob, returned and erased before the inverse clock transform.

A separate estimate prepares any \(\xi_j\) from \(\xi_0\) or
\(\xi_m\) to error \(O(\sqrt{I+\zeta})\) in one call of cost
\(O(L)\), also under coherent choice of \(j\). Use just the
midpoint at sample zero in the respective orientation. By
Lemma~\ref{lem:strip} with the rounded derivative, the real overlap
deficit with the clean \emph{unit} target is \(O(I+c\lambda+\nu)\).
This inner product equals that of the whole physical output with
the target, so unitarity gives the stated vector estimate.
For the whole protocol with \(I\le a\delta^2\), take \(a>0\)
sufficiently small, choose rounding with \(c\lambda\) arbitrarily
small and take \(\nu\) a sufficiently small multiple of \(\delta^2\).
The single prescribed sample then costs only \(O(\log_2(2/\delta))\)
without a clock or selector test.

\section{Varying the stored amplitudes}\label{sec:pulse}

We will keep a large part of a comparison vector inside the
construction during the middle steps. At the two ends this part
has norm \(O(1/T)\), so the cost of approximating its preparation
is correspondingly small. We work first with the analytic list
identities and include the finite errors below.

\subsection{Stationary storage weights}
For every \(j=0,\ldots,m\) use the two lists of
Lemma~\ref{lem:list} for \([0,j]\) and \([j,m]\), called prefix
\((+)\) and suffix \((-)\). Orient both roots from \(j\), with
first argument \(H_j^B\) and second arguments \(-H_0^B/2\)
and \(H_m^B/2\), respectively. For an empty interval use an
identity root with two distinct ports. Its functional vanishes.
Distribute unit weight \(w_{je}\) over the combined nonroots,
splitting equally between nonempty lists and using
\eqref{eq:listweight} within each. There is at least one such
list. Let \(a(e)\) be the vertex of the normalized first argument
of entry \(e\). The matrix with columns
\((\sum_{e:a(e)=i}w_{je})_i\) is stochastic. It has a stationary
probability vector \(d=(d_j)\), by a limit point of Ces\`aro
averages of iterates on the finite simplex. Discard the lists of
zero-weight \(j\). Set
\[
 r_e=d_j/4\quad\text{on each root},\qquad
 r_e=d_jw_{je}/2\quad\text{on nonroots}.
\]
Half the mass stays at \(j\) and half follows the stochastic
matrix. Therefore
\begin{equation}\label{eq:weights}
 \sum_{e:a(e)=i}r_e=d_i,\qquad
 \sum_{\rm nonroot}\frac{d_j^2}{r_e}\|P'_e\|^2
 =2\sum_j d_j\sum_e\frac{\|P'_e\|^2}{w_{je}}
 \lesssim m(I+\zeta).
\end{equation}
The inner sum is over nonroots of \(j\). In particular
\(d_j/\sqrt{r_e}=O(\sqrt m)\), without any lower bound on
positive stationary probabilities.

\subsection{Step arrays}
Let \(T\ge10\) be an integer. Define scalar amplitudes
\[
 h_i=\frac{10}{T}+\frac{i(T-1-i)}{T^2}\quad (0\le i<T),
 \qquad h_{-1}=h_1,\quad h_T=h_{T-2}.
\]
These are unrelated to the window \(h(t)\). For \(1\le t\le T\)
use
\[
 \bar h_t=(h_t+h_{t-2})/2,\qquad
 k_t^\pm=\frac{2\pm(T+1-2t)/T}{T}\quad(2\le t\le T-1),
 \qquad f_t^\pm=\bar h_t k_t^\pm,
\]
where \(k_t^\pm=0\) outside the indicated range. Then
\begin{equation}\label{eq:profiles}
 k_t^+-k_t^-=h_t-h_{t-2},\qquad
 f_t^+-f_t^-=(h_t^2-h_{t-2}^2)/2 .
\end{equation}
The reflected endpoints give zero on both sides there. In the
interior \(\bar h_t=h_{t-1}-T^{-2}\), and the supremum and
total variation of each \(k^\pm\) are \(O(T^{-1})\).

Suppress the edge index, let \(a=a(e)\), \(b\) be the other
end, \(r=r_e\), and \(H\) the normalized first argument. Denote
its physical unitary by \(\op\). Write \(q_i=\sqrt r\,h_i H\).
At each step the first column below is the incoming comparison
list. The second is the desired list just before the calls.
\emph{Every entry in this array is divided by \(\sqrt2\).}
\begin{equation}\label{eq:array}
 \begin{array}{c|cc}
 &\text{incoming}&\text{desired}\\ \hline
 a&q_{t-2}-\op^*p'_t&q_t+\op^*p'_t\\
 b&\op q_{t-1}+p_t&\op q_{t-1}-p_t
 \end{array}
\end{equation}
For a nonroot in the list of sign \(\sigma\) put
\[
 p'_t=\frac{d_j}{\sqrt r}k_t^\sigma P'_e,\qquad
 p_t=\frac{\bar h_t}{h_{t-1}}p'_t .
\]
Project the lists onto success and test the difference of squares,
incoming less desired. The contribution at \(a\) is
\[
 \tfrac r2(h_{t-2}^2-h_t^2)\rho_a
 -2\sqrt r\,\bar h_t\Re\langle\Pi_a\op^*p'_t,M_aH\rangle .
\]
At \(b\) it is
\(2\sqrt r\, h_{t-1}\Re\langle p_t,M_b\Pi_b\op H\rangle\).
All quadratic terms in \(p_t,p'_t\) cancel. The two cross terms
give \(d_j f_t^\sigma\J(O_e,H,P'_e)\) up to the block errors.

Apply the forward and inverse calls to opposite ports. The two
differences from the next incoming list have numerators
\(\op^*(p'_{t+1}-p_t)\) and \(p'_t-p_{t+1}\).
Since \(h_{t-1}\ge10/T\),
\[
 |k_t^\sigma|\,|\bar h_t/h_{t-1}-1|\le3/(10T^2).
\]
Taking direct-sum norms over ports, then summing over time, costs
\(O(\sqrt{m(I+\zeta)}/T)\) by \eqref{eq:weights} and the total
variation bound. This order of the two sums matters.

\subsection{Correcting each root on success}
At a root put \(P_b=H_b^B\), \(H=H_j^B\),
\(\beta_t=-\sqrt{d_j}k_t^+\) for a prefix and
\(\beta_t=+\sqrt{d_j}k_t^-\) for a suffix. Use \eqref{eq:array}
at \(a\) with \(p'_t=\beta_tP_b\). At \(b\) replace its two
entries by
\begin{equation}\label{eq:root}
 (Z_t+\beta_{t-1}P_b)/\sqrt2,\qquad
 (Z_t-\beta_{t+1}P_b)/\sqrt2,
\end{equation}
where
\begin{align*}
 E&=\Pi_b\op H-P_b,\qquad
 \gamma_t=\frac{2\bar h_t k_t^\sigma}
                   {k_{t-1}^\sigma+k_{t+1}^\sigma},\\
 Z_t&=\op q_{t-1}+\sqrt r\,(\gamma_t-h_{t-1})E .
\end{align*}
Use zero for a zero denominator. Each nonzero numerator has
positive denominator. In the interior \(3\le t\le T-2\) the
affinity of \(k_t^\sigma\) gives \(\gamma_t=\bar h_t\).
At \(1,2,T-1,T\) both \(\gamma_t,h_{t-1}=O(1/T)\), since every
nonzero neighboring \(k\) is at least \(1/T\). Thus
\(\sum_t|\gamma_t-h_{t-1}|=O(1/T)\).
For comparisons between successive steps, replacing all \(Z_t\)
by \(\op q_{t-1}\) in both columns costs a total
\(O(\sqrt{I+\zeta}/T)\) by \eqref{eq:projected} and \(\sum r_e=1\).
After replacement the inverse gives
\((q_{t-1}-\op^*\beta_{t+1}P_b)/\sqrt2\) and the forward call
gives \((\op q_t+\beta_tP_b)/\sqrt2\), exactly the next
uncorrected inputs.

For the within-step match keep the correction. Put \(h'=h_{t-1}\),
\(\beta_-=\beta_{t-1}\), \(\beta_+=\beta_{t+1}\), and
\[
 \ell_{e,t}=\sqrt r\,h'(\beta_-+\beta_+)+(\beta_-^2-\beta_+^2)/2.
\]
Then \(\Pi_b Z_t=\sqrt r(h'P_b+\gamma_t E)\), while its failure
part is unchanged. Since
\(\gamma_t(\beta_-+\beta_+)=2\bar h_t\beta_t\), the projected
difference of squares at \(b\) equals
\begin{equation}\label{eq:rootdiff}
 \ell_{e,t}\rho_b+
 2\sqrt r\,\bar h_t\beta_t
 \bigl(\Re\langle P_b,M_b\Pi_b\op H\rangle-\rho_b\bigr).
\end{equation}
The common quadratic term in \(E\) cancels. Combine with the
\(a\) row. Since \(2\sqrt r\,\bar h_t\beta_t\) is
\(-d_jf_t^+\) or \(d_jf_t^-\), this gives the required root
functional including the factor \(1/2\) in its second argument,
the storage term, and
\((\ell_{e,t}-2\sqrt r\,\bar h_t\beta_t)\rho_b\).
This calculation includes identity roots.

\subsection{Endpoint masses}
By \eqref{eq:weights} and \eqref{eq:profiles}, the sum of all
required functionals and storage is
\begin{align*}
 &\sum_j d_j\bigl[
 f_t^+(\rho_j-\rho_0)+f_t^-(\rho_m-\rho_j)
        +(h_{t-2}^2-h_t^2)\rho_j/2\bigr]\\
 &\hspace{35mm}=-f_t^+\rho_0+f_t^-\rho_m .
\end{align*}
The extra terms from \eqref{eq:rootdiff} replace the endpoint
coefficients by the respective sums of \(\ell_{e,t}\).
Add incoming and desired external slots \(x_t u_0,y_t u_m\)
at times \(0,m\), with nonnegative amplitudes given by
\begin{equation}\label{eq:external}
 x_t^2=-\sum_{\rm prefix\ roots}\ell_{e,t},\qquad
 y_t^2= \sum_{\rm suffix\ roots}\ell_{e,t}.
\end{equation}
Indeed, putting \(k_\pm=k_{t\pm1}^\sigma\), a summand is
\[
 \tfrac12 d_j(k_-+k_+)\bigl[h'\pm(k_+-k_-)\bigr],
\]
with plus for a prefix and minus for a suffix. The bracket is
at least \(7/T\). Each sum over \(t\) is bounded above and below
by absolute positive constants, by \(k_\pm\le3/T\) and restriction
to the middle third for the lower bound. Time reversal gives
\(x_t^2=y_{T+1-t}^2\). All retained tests now cancel.

\subsection{Physical matching and the two boundary preparations}
Pair the port names in the two columns at each time, using a
minus sign on failure at \(a\) and plus at \(b\). The failure
vectors at \(a\) have opposite signs and those at \(b\) coincide,
also in \eqref{eq:root}. On success trace out all Alice's labels,
including the clock, separately at each time vertex. Retain the
data, reference and both full level spaces. Insert the expectation
of any retained test in \(\chi\) in the analytic identities.
Only cross terms use \eqref{eq:block}, because equal projected
squares have canceled.

More quantitatively, the sum of squared norms per step is
\(O(1+m(I+\zeta))\) by \eqref{eq:weights}, bounded scalar
profiles and \(\sum_jd_j=1\). The block error is therefore at most
\(O(S^{-200}(1+m(I+\zeta)))\) by Cauchy--Schwarz. The
\(S^{-250}\) grid errors are summed over \(O(m^2)\) entries,
with \(d_j/\sqrt r=O(\sqrt m)\) and bounded \(h,\gamma,k\)
and \(\bar h_t/h_{t-1}\). Testing with independent signs gives
summed trace norm at most \(S^{-120}\) for large \(S_0\).
By Lemma~\ref{lem:match} a time-preserving unitary on Alice's
labels matches the success lists to norm \(S^{-60}\).
Implement the signed port permutation first and the remaining
label change only on success. The unchanged time and pad flags
can be coherently copied and erased. Bob keeps no copy of a label
being mixed. Expose only the current external pair and the common
internal space, then apply the calls, leaving other external slots
idle. Port and sample instructions, unlike the selector itself,
have polynomial range in \(S\) for \(T=O(S^3)\). Copy each
instruction during its controlled operation and reverse the copy
before mixing its label. For a port displacement the new directed
port determines the old one.

We detail the boundary states, which are needed to avoid a fixed
insertion error. At entrance \(k_1^\pm=\beta_0=\beta_1=0\).
Up to the above \(Z_1\) replacement the internal entries are
\((q_{-1},\op q_0)/\sqrt2\). After the last calls
\(k_T^\pm=\beta_T=\beta_{T+1}=0\), leaving
\((q_{T-1},\op q_T)/\sqrt2\) up to the \(Z_T\) replacement.
Their respective total squared scalar masses are
\((h_{-1}^2+h_0^2)/2=(h_{T-1}^2+h_T^2)/2\).
The common normalizing factor has square
\[
 \mathcal N^2=\sum_{t=1}^T x_t^2+(h_{-1}^2+h_0^2)/2
              =\sum_{t=1}^T y_t^2+(h_{T-1}^2+h_T^2)/2
              \asymp 1 .
\]
On one actual input, Alice prepares the scalar tag amplitudes
divided by \(\mathcal N\). On internal tags prepare \(\xi_{a(e)}\)
by the unwindowed call of Section~\ref{sec:finite}, attach the
normalized label profile of \(w_N\), and on the second kind of
tag actually apply the full \(\op\). At exit invert the corresponding
preparation starting from \(\xi_m\), using reverse unwindowed
calls. The tags are controls throughout these preparations. Fresh
clean work may be used for the first call, and the subsequent
unitary preserves the earlier vector error even on dirty work.
The internal coefficients have direct-sum norm \(O(1/T)\), hence
the combined boundary loss is
\(O((\sqrt{I+\zeta}+S^{-85})/T)\).
For external tags \(u_0=w_N\xi_0\) and the final packet adds
\(O(S^{-85})\) by \eqref{eq:packet}. The discrepancy of the
finite profile norms from one is included in these allowances.

For the selector control use
\(k=\lceil2\log_2(100T/\delta)\rceil\) independent uniform
products of the paired Pauli stabilizers \(XX,ZZ\) at each step.
The selector is a product of Bell pairs. Its joint eigenvalue
is always \(+1\) on every chosen product. Each other joint
character passes all checks with probability \(2^{-k}\).
Each product factors into two local involutions after canceling
opposite scalar phases. Prepare a control in \(\ket{+}\), apply
the first controlled involution, send the control for the second
and return it. A Hadamard gives the parity coherently. Erase the records after the
label-only correction, which preserves the tested subspaces.
The local pad flags cost a constant. The expected squared norm
difference from the ideal selector control on a fixed unit input
is at most \(4\,2^{-k}\), by resolving the joint characters.
Telescope with an ideal prefix on the actual normalized initial
state and an implemented suffix. Some fixed table of tests costs
at most \(2T2^{-k/2}\) in norm for the given prior. No test of
the level state is performed.

Combining the step, transition and boundary errors gives
\begin{equation}\label{eq:pulse}
 O\bigl(\sqrt{m(I+\zeta)}/T+TS^{-60}+S^{-85}\bigr)+2T2^{-k/2}.
\end{equation}
Choose \(T=\max\{10,\lceil K\sqrt{m(I+\zeta)}/\delta\rceil\}\)
with \(K\) sufficiently large. Since \(I\le2C\) and \(C\le c\),
\(T=O(S^3)\). Increasing \(S_0\) absorbs the finite errors.
Each step and the bounded number of boundary calls cost \(O(L)\).
For \(C\ge L\), \(m=O(C/L)\), giving \eqref{eq:firstpower}.
Use the original protocol when cheaper, including \(C<L\).

\subsection{Why a smaller error power fails}\label{sec:flag}
If Bob initially has no information on a uniform \(k\)-bit string,
after total cost \(q\) his guessing probability is at most
\(2^{2q-k}\). Local processing and sending away data cannot help.
On receiving a \(d\)-dimensional register, pinching gives
\(\rho^x_{BM}\le d\,\rho_B^x\otimes\one_M\). Taking the partial
trace of a guessing POVM and dividing by \(d\) gives another POVM,
so success increases by at most \(d^2\). This allows feedback
and entanglement.

For \(0<\delta\le1/8\) put \(p=16\delta^2\). Share flags
\(\sqrt{1-p}\ket{00}+\sqrt p\ket{11}\).
Only on flag one Alice swaps a \(k\)-qubit input into a blank
message. She always sends the message. Tracing Alice's retained
flag makes Bob's flag classical and independent of the reference.
Thus \(C=k,\ I\le2pk\) on every source, with equality for the
purified uniform source. There the projection onto Bob's flag one
and a correct basis guess of the reference string has norm
\(\sqrt p\). A simulation within \(\delta\) has projected norm
at least \(3\delta\). Thus \(2^{2q-k}\ge9\delta^2\), or
\[
 q\ge k/2+\log_2(3\delta).
\]
With \(k=\lceil\delta^{-2}\rceil\), any
\(\delta^{-\beta}\sqrt{CI}\) with \(\beta<1\) is \(o(k)\) even
with fixed polylogarithmic factors and an additive polylogarithm.
This tests the coherent worst-case cap, including the prior-free
version. For a different expected-cost lower bound for redistribution
see \cite[Theorem~5.3]{AGHY}, which gives \(I\epsilon^{-p}\)
for each \(0<p<1\) on error-dependent instances at small error.

\section{Rounding to local unitaries}\label{sec:round}

We now turn to the small-information regime. A near-perfect
transition represented by four Gram bounds can be rounded with
no communication. The same four constraints appear in
\cite[Definition~4.8]{RV}. A constant-factor comparison, such
as the polar-decomposition rounding of
\cite[Theorem~1.4]{NRV}, alone would leave a fixed error in
this application. We need a transition approaching one with its
input overlap. Here the number of replicated letters tends to
infinity, whereas Proposition~\ref{prop:series} fixes the message
dimension and increases only the moment cutoff.
The free-group Chebyshev sign-rounding argument in Lemma~\ref{lem:sign}
is shared with the author's companion manuscript on sharp near-one
rounding for quantum XOR and binary affine games, where the same
construction yields near-one entangled rounding bounds.

\begin{lemma}[Local sign rounding]\label{lem:sign}
Let \(K=\sum_i a_i\otimes b_i\) for finite rectangular factors
satisfying
\[
 \sum_i a_i^*a_i,\quad\sum_i a_i a_i^*,\quad
 \sum_i b_i^*b_i,\quad\sum_i b_i b_i^*\ \le\ \one
\]
on the respective spaces. For unit vectors \(\psi,\phi\) with
a common spectator reference suppose
\(u=1-\Re\langle\phi,K\psi\rangle\in[0,1/2]\).
For any \(\eta>0\) there are local unitaries on padded spaces
and a finite maximally entangled pair, returned in the ideal
target, giving squared vector error at most
\begin{equation}\label{eq:sign}
 K_1 u\ln(2/u)+\eta
\end{equation}
for an absolute \(K_1\), with the continuous convention at zero.
\end{lemma}

\begin{proof}
Pad each side to squares. Its row and column deficits have equal
trace \(s\). In their respective eigenbases with eigenvalues
\(r_i,c_j\), adjoin \(\sqrt{r_i c_j/s}\ket i\bra j\) if \(s>0\).
Use disjoint indices for the two sides, pairing each added matrix
with zero on the other side. Both Grams become identity without
changing \(K\). Set
\[
 A_i=\begin{pmatrix}0&a_i^*\\a_i&0\end{pmatrix},\qquad
 B_i=\begin{pmatrix}0&b_i^*\\b_i&0\end{pmatrix},\qquad
 D=\sum_i A_i\otimes B_i .
\]
The square sums are identity, hence \(D\) is a Hermitian contraction
by row-column factorization. Between equal tags \(00,11\) it acts
by the off-diagonal \(K,K^*\). On
\(v=(\ket{00}\psi+\ket{11}\phi)/\sqrt2\) its expectation is \(1-u\).

Use Lemma~\ref{lem:words} with \(d\) replicates per index. On
two copies of the representation space share a flat pair \(\Phi\).
Form
\[
 X=d^{-1/2}\sum_{i,j} A_i\otimes G_{ij},\qquad
 Y=d^{-1/2}\sum_{i,j} B_i\otimes G_{ij},\qquad 1\le j\le d .
\]
Let \(p_0=1,\ p_1=x,\ p_{k+1}=xp_k-p_{k-1}\). For each fixed
\(a,b\) we claim the operator norm limit on the fixed data spaces
\begin{equation}\label{eq:cheb}
 \bra{\Phi}p_a(X)\otimes p_b(Y)\ket{\Phi}
 \ \longrightarrow\ \one_{\{a=b\}} D^a
 \qquad (M,d\to\infty).
\end{equation}
For powers \(X^a,Y^b\), the word read by the normalized trace
is the first auxiliary word followed by the reversed second
auxiliary word. Only the auxiliary matrices are transposed.
For cutoff \(M\ge a+b\), odd total length gives zero. At total
length \(2h\) a canceling word uses at most \(h\) distinct letters.
Fewer give \(O(1/d)\) after normalization, for fixed data and
degree. When exactly \(h\) occur, every letter occurs twice and
the pairing is noncrossing. Indeed cancellation joins an adjacent
pair after removing the intervening pairs. Conversely each such
pairing with distinct pair letters reduces to empty.

For an assignment of data indices to the pairs, with \(m_i\)
pairs of index \(i\), the multiplicity of replicate choices is
\(\prod_i(d)_{m_i}=d^h+O(d^{h-1})\), using falling factorials.
Remove internal pairs from the inside using the square sums.
With \(r\) through pairs the two data products have indices in
the same order, so the sum is \(D^r\). For instance two through
pairs give \(A_iA_j\otimes B_iB_j\) even if the factors
anticommute. The trace distinguishes the auxiliary products
\(G_iG_jG_jG_i\) and \(G_iG_jG_iG_j\) for distinct letters.
Each half pairing is a nonnegative up-down walk ending at \(r\).
A down step closes the last opening and the unmatched openings
join uniquely across the halves. Write \(b_{ar}\) for the
number of such walks of length \(a\). The power limit is
\(\sum_r b_{ar}b_{br}D^r\). The recurrence gives
\(x^a=\sum_r b_{ar}p_r(x)\). Triangular inversion proves
\eqref{eq:cheb}.

For the semicircle probability
\(\dd\nu(x)=\sqrt{4-x^2}\dd x/(2\pi)\) on \([-2,2]\),
the \(p_k\) are a complete orthonormal system. This follows from
\(p_k(2\cos\theta)=\sin((k+1)\theta)/\sin\theta\) and polynomial
density. Taking one degree zero in \eqref{eq:cheb} gives convergence
in moments to \(\nu\) of the marginal spectral laws on each fixed
unit data vector, with normalized auxiliary trace. The second
moment gives tightness and higher even moments give uniform
integrability for each fixed power. The limiting even moments
force support in \([-2,2]\), hence uniqueness by polynomial density.
Since zero has no limiting atom, the squared \(L^2\) error of any
fixed polynomial approximating sign converges as well, by truncating
tails. Polarization on a finite basis gives uniformity on the fixed
data space.

Use the actual local unitaries \(\sgn X,\sgn Y\), assigning \(+1\)
at zero. In their joint matrix element replace one sign at a time
by a polynomial, using Cauchy--Schwarz with the other sign of norm
one and then with the first polynomial of bounded limiting marginal
\(L^2\) norm. Taking the semicircle expansions to sign gives limit
\[
 g(D)=\sum_{k\ {\rm odd}}\beta_kD^k,\qquad
 \beta_k=\left|\int\sgn(x)p_k(x)\dd\nu(x)\right|^2 .
\]
This argument allows large exceptional eigenvalues in the finite
models. Parseval gives \(\sum\beta_k=1\). Before squaring the
coefficients are integrals of
\((2/\pi)\sgn(\cos\theta)\sin((k+1)\theta)\sin\theta\).
Integration by parts on the two half intervals gives
\(\beta_k=O((k+1)^{-2})\). For \(z=1-x\in[0,2]\), sum
\(\beta_k\min(2,kz)\) by splitting at \(1/z\), obtaining
\(1-g(x)\lesssim z\ln(2\ee/z)\).
Concavity in \(z\) applied to the spectral measure in \(v\)
bounds the deficit by \(O(u\ln(2/u))\). Oddness makes the
expectation of \(g(D)\) in \(v\) precisely the real transition
between the two equal-tag endpoints. The algorithm starts on tag
\(00\) and aims at \(11\), which can be flipped back locally.
The squared distance of unit vectors is twice their real overlap
deficit. Choosing finite \(M,d\) sufficiently large gives
\eqref{eq:sign}, including \(u=0\).
\end{proof}

\subsection{Rational shifts close to isometries}\label{sec:rational}
Suppose the columns \(U_i,V_i\) in \eqref{eq:cross} have input
Grams bounded by one and the two weighted row bounds
\eqref{eq:rows} with common constant \(M_0\ge1\).
For any \(\lambda>0\), choose fine bins with a positive rational
\(m_i/n_i\) in each satisfying \(|\ln(m_i/n_i)-p|\le\lambda\)
throughout the bin. Truncate and take common real modes as before.
Bessel gives row bounds with multipliers \(n_i/m_i,m_i/n_i\)
and constant \(M_0\ee^\lambda\). The following construction works
also for any finite lists with these bounds.

Take an independent paired space for each entry of the finite
list. For ratio \(m/n\) let level \(l=0,\ldots,H\) have dimension
\(m^l n^{H-l}\). Identify levels \(l,l+1\) with \(n,m\) copies
of a common space of dimension \(q=m^ln^{H-l-1}\).
Let \(J_{uv}\) be \(\ket u\bra v\otimes\one_q\) summed over
successive steps, zero at overflow, \(1\le u\le m,\ 1\le v\le n\).
Replace the two \emph{tensor factors} \(U_i,V_i^*\) by
\begin{equation}\label{eq:rational}
 U_i\otimes J_{uv}/\sqrt m,\qquad
 V_i^*\otimes J_{uv}/\sqrt n .
\end{equation}
Here \(\sum J_{uv}^*J_{uv}=m\one_{\{l<H\}}\) and
\(\sum J_{uv}J_{uv}^*=n\one_{\{l>0\}}\). Thus the first column
and second row bounds persist. The other two acquire exactly
the indicated multipliers. Divide each family by
\(\sqrt{M_0\ee^\lambda}\) to obtain the four bounds of
Lemma~\ref{lem:sign}.

Use the uniform superposition of paired flat vectors across levels.
At the next level the coefficient of each new basis pair is
\(n/\sqrt{nq\,mn}=1/\sqrt{mq}\). Every two-sided shift in the
sum therefore has, after summing its \(u,v\), transition overlap
\(H/(H+1)\) on its paired state. Other level factors are unchanged.
The entire original real transition is multiplied by
\[
 \frac{H}{(H+1)M_0\ee^\lambda}.
\]
This construction controls a matrix element on a common catalyst.
The sign lemma then gives a whole-vector estimate.

\subsection{A sufficient threshold on all sources}
Use the second strip of Section~\ref{sec:strip} at \(t=0\) for
the whole trajectory, with the rounded cut gates and arbitrarily
fine mesh \(\kappa\) in place of the rounding parameter. Write
\(x,y\) for the ideal endpoints. Lemma~\ref{lem:strip} and
\eqref{eq:poisson} give, since both deficits are nonnegative,
\begin{equation}\label{eq:edge}
 \int_\R\sech(2\pi s)\bigl(1-\Re\langle y,T(s)x\rangle\bigr)\dd s
       \lesssim I+c\kappa
\end{equation}
and the corresponding top bound. Already a real normalized
Gaussian of width \(R\) has translated squared norms
\(\ee^{1/(4R^2)}\) and squared modulus bounded by a finite
multiple of \(\sech(2\pi s)\). For a quantitative threshold use
the following more localized window.

Choose a nonnegative smooth \(L^2\)-unit function supported on
\([-1,1]\). Dilate it preserving its norm to width \(R\ge2\),
convolve with a fixed centered Gaussian of integral one and
normalize in \(L^2\), giving a real entire window \(g\). Then
\begin{equation}\label{eq:smoothed}
 \|g(\cdot\pm\ii/2)\|_2^2=M_0\le1+O(R^{-2}),\qquad
 |g(s)|^2\lesssim \ee^{2\pi R}\sech(2\pi s).
\end{equation}
Indeed the dilate has Fourier profile
\(\sqrt R\,\widehat f(Rp)\). Convolution multiplies it by
\(\ee^{-ap^2}\) for fixed \(a>0\), so the normalizer is bounded
away from zero by scaling. The squared Fourier modulus is even.
The translated squared norms use weight \(\cosh p\), giving
\(M_0\ge1\) and excess \(O(R^{-2})\) by
\((\cosh p-1)\ee^{-2ap^2}\lesssim p^2\) and the squared derivative
norm of the dilate. The Gaussian tail beyond the support bounds
the modulus by a constant times
\(\exp(-a'(|s|-R)_+^2)\). Completing the square gives the second
bound.

Use Lemma~\ref{lem:fourier} with \(g\) for both columns on the
bottom edge. By \eqref{eq:edge} the real overlap deficit is at
most \(O(\ee^{2\pi R}(I+c\kappa))\).
Section~\ref{sec:rational} gives a four-Gram tensor of deficit
\begin{equation}\label{eq:predeficit}
 O(R^{-2}+\ee^{2\pi R}I)+\text{arbitrarily small slack}.
\end{equation}
Here one first fixes \(R\), then takes the mesh and bin error
small, mode projections accurate and finite heights large.
Set \(R=K\delta^{-1}\sqrt{\ln(2/\delta)}\) with \(K\) large.
For \(I\le\exp(-A\delta^{-1}\sqrt{\ln(2/\delta)})\) choose
\(A>2\pi K\) sufficiently large. The deficit is at most a
sufficiently small multiple of \(\delta^2/\ln(2/\delta)\).
Lemma~\ref{lem:sign} proves the lower bound in
\eqref{eq:threshold}. In particular \(I=0\) permits arbitrary
positive accuracy with finite resources. We make no assertion
of exact attainment at zero tolerance.

For fixed \(\delta\), use the local protocol below this threshold.
Above it \(C\ge1\) and \(1=O_\delta(\sqrt{CI})\), proving the
multiplicative assertion of Theorem~\ref{thm:compression} by
\eqref{eq:logfree}.

For real normalized windows of Lemma~\ref{lem:fourier}, for which
\(M_0=\int_\R\cosh(p)|\widehat g(p)|^2\dd p\), there is a limitation
to this use of \eqref{eq:smoothed}. Whenever
\(M_0-1\le u\), \(\cosh p-1\ge p^2/2\) implies
\(\|g'\|_2^2\le2u\), hence \(\|g\|_\infty^2\le2\|g'\|_2\)
by integrating the derivative of \(|g|^2\). At small \(u\),
at least half its mass lies outside \(|s|\le c_0/\sqrt u\)
for a small absolute \(c_0\). A majorant \(B\sech(2\pi s)\)
for \(|g|^2\) must therefore have
\(B\gtrsim\exp(2\pi c_0/\sqrt u)\). This limitation concerns
that proof mechanism. The obstruction in Section~\ref{sec:path}
applies to every choice of local protocol.

\section{Preserved classical inputs}\label{sec:classical}

The polynomial threshold \eqref{eq:safe} rests on two descriptions
of the same final workspace, one determined by each input label.
This is a coherent form of correlated sampling. Earlier sampling
results include Dinur, Steurer and Vidick \cite[Lemma~17]{DSV}
and Song's smooth sampling \cite[Section~4.1]{Song}, in the form
stated in
\cite[Fact~2.22]{Jain}. The latter formulation bounds the mean
squared purified distance of a designated state and allows discarded
environments. We require the purifying reference and the returned
auxiliary vector in the same estimate.

\subsection{Two descriptions}
Let \(\theta\) be the initial workspace and \(\psi_{xy}\) the
final unit workspace on labels \(x,y\). On tracing the reference,
each cut marginal on one side is block diagonal in its own label.
Use the rounded cut construction within these blocks, with common
padded dimensions and mesh \(\kappa\). The second strip preserves
the labels. By \eqref{eq:edge} and its upper-edge counterpart
choose a single sample on each edge whose deficit averaged over
\(\mu\) is \(O(I+c\kappa)\).

For the bottom sample stack \(A_j\) and \(B_j^*\) in a common
history space \(F\), completing the contractions to isometries
with disjoint extra flags. We obtain maps
\(X_x:A_{\rm in}\to A_{\rm out}F\) and
\(Y_y:B_{\rm out}\to F B_{\rm in}\) with
\[
 \E_\mu\|(X_x\otimes\one)\theta-(\one\otimes Y_y)\psi_{xy}\|^2
       \lesssim I+c\kappa .
\]
Indeed the real overlap is exactly the real tensor transition.
On the top stack \(A_j^*,B_j\) to obtain
\(W_x:A_{\rm out}\to A_{\rm in}E\) and
\(Z_y:B_{\rm in}\to E B_{\rm out}\) with
\[
 \E_\mu\|(W_x\otimes\one)\psi_{xy}-(\one\otimes Z_y)\theta\|^2
       \lesssim I+c\kappa .
\]
Apply \(W_x\) to the first estimate and \(Y_y\) to the second.
With identity factors implicit and tensor factors reordered,
\[
 u_x=W_x X_x\theta,\qquad v_y=Y_y Z_y\theta
\]
on \((A_{\rm in}E):(F B_{\rm in})\) both approximate
\((W_x\otimes Y_y)\psi_{xy}\) in mean squared norm \(O(I+c\kappa)\).
Consequently \(D_0=\E_\mu\|u_x-v_y\|^2\lesssim I+c\kappa\).

\begin{lemma}[Coherent sampling]\label{lem:sampling}
Given these finite local descriptions, from blank workspace and
the copied input law the parties can create \(u_x\) coherently,
with unchanged labels and returned resources in the ideal vector,
at squared error \(O(\sqrt{D_0}\ln(2/D_0))\) plus arbitrary slack
for small \(D_0\). At zero take the continuous limit.
\end{lemma}
\begin{proof}
Identify \(u_x,v_y\) with coefficient matrices \(A=A_x,B=B_y\)
of Hilbert--Schmidt norm one, using
\(\ket A=\sum A_{ij}\ket{i,j}\). Fix a nonnegative even smooth
\(L^2\)-unit function \(f\) supported in \([-1,1]\).
For \(0<z<1\) set
\[
 F_q(s)=z^{-1/2} f((q-2\ln s)/z)\quad(s>0),\qquad F_q(0)=0 .
\]
For column number \(j\) take the two maps from a scalar to the
columns
\[
 A F_q(|A|)e_j,\qquad F_q(|B|)^{\mathsf T}e_j .
\]
Use direct sums controlled by the local labels. Sum over \(j\)
and integrate in \(\dd q\). The cross as a vector has coefficient
matrix \(\int A F_q(|A|)F_q(|B|)\dd q\). The transpose on the
second column is important here. For \(s>0\),
\[
 \int F_q(s)^2\dd q=1,\qquad
 \int\ee^{\pm q}F_q(s)^2\dd q
   =s^{\pm2}\int \ee^{\pm zu} f(u)^2\dd u
   =s^{\pm2}(1+O(z^2)).
\]
Hence Alice's unweighted column sum is one, from
\(\tr|A|^2=1\). Bob's unweighted row sum is the transposed support
projection of \(|B|\). Alice's row sum weighted by \(\ee^{-q}\)
is bounded by \(1+O(z^2)\) by cancellation of nonzero squared
singular values, and Bob's column sum weighted by \(\ee^q\)
is bounded by \((1+O(z^2))\tr|B|^2\).

In the two spectral bases \((s_r,a_r),(t_l,b_l)\) of
\(|A|,|B|\), the real overlap with \(u_x\) is
\[
 \sum_{r,l}s_r^2|\langle a_r,b_l\rangle|^2
                \int F_q(s_r)F_q(t_l)\dd q .
\]
For \(s>0,t\ge0\) the loss satisfies
\[
 s^2\left(1-\int F_q(s)F_q(t)\dd q\right)
               \lesssim (s-t)^2/z^2 .
\]
For \(s/2\le t\le 2s\), use half the squared distance between
two translates and the \(L^2\) derivative bound for \(f\).
Otherwise the parenthesis is at most one and \(|s-t|\ge s/2\).
Thus the loss is
\(O(\||A|-|B|\|_{\hs}^2/z^2)=O(\|A-B\|_{\hs}^2/z^2)\).
For the last estimate dilate each matrix to the self-adjoint
off-diagonal matrix with upper-right block that matrix.
The scalar absolute value contracts Hilbert--Schmidt distance
on self-adjoints by expansion in the two eigenbases. Take the
lower diagonal block of the absolute values, losing at most
a factor two on squared norms.

Use common real modes for the finite families and the shifts
\eqref{eq:rational} on the two tensor factors. We obtain deficit
\(O(z^2+D_0/z^2)\) plus arbitrary slack on the copied purification.
Take \(z=D_0^{1/4}\), or take \(z\) sufficiently small at zero.
Apply Lemma~\ref{lem:sign}. In the completion pad and fill defects
separately within each input label, using unmatched indices.
Every resulting sign unitary preserves the labels, so the squared
error on the purification is the mean squared vector error,
including its phases.
\end{proof}

\subsection{Supplying and absorbing fixed pairs}
A fixed pure pair \(\theta\) can be absorbed locally to arbitrary
accuracy by a finite catalyst. This is the approximate conversion
phenomenon of van Dam and Hayden \cite{vDH}, see also
\cite[Example~4.13]{RV}. For a direct construction, superpose
equal level labels \(l=0,\ldots,H\) uniformly, with \(l\) copies
of \(\theta\) and \(H-l\) blank pairs at level \(l\).
Swap the incoming pair into the first blank by local control,
then increment both labels cyclically. Only the wraparound branch
is exceptional. The norm error is at most \(2/\sqrt{H+1}\)
by orthogonality. Reversing supplies a fixed pair. These operations
require no input-dependent environment.

Absorb the actual initial \(\theta\) this way. Use
Lemma~\ref{lem:sampling} and undo \(W_x,Y_y\) by local unitary
extensions of the inverses on their images. The triangle inequality
with the common description gives squared error
\(O(\sqrt I\ln(2/I))\) plus arbitrary slack at small \(I\), by
choosing \(\kappa\) sufficiently small. Thus a sufficiently small
absolute \(c>0\) in \eqref{eq:safe} works. The common initial
workspace and the retained controls are used here.

\section{A one-qubit obstruction}\label{sec:path}

Small conditional mutual information ensures an accurate marginal
recovery channel \cite[eqs.~(2)--(3)]{FR}, with unsquared fidelity
at least \(2^{-I/2}\). Aligning a purification of that channel's
output could require a joint operation on the sender and the
receiver's environment. At zero information the exact Markov
structure permits local redistribution to arbitrary accuracy
\cite[Section~1.2 and Figure~2]{ABHJNT}. Can and Wilde
\cite[Corollary~7.1]{CW} exhibit faithful states with classical
outer registers, vanishing conditional mutual information and
vanishing fidelity for the ordinary Petz reconstruction.
Here we bound every aided local implementation
of the pure redistribution target.

\subsection{An invariant with a dimension-free continuity bound}
For a unit vector \(v\) on \(LBR\) put
\begin{equation}\label{eq:invariant}
 F_v(t)=\langle v,(\rho_L^{\ii t}\otimes\rho_B^{-\ii t}\otimes\one_R)v\rangle
       =\tr\rho_{BR}^{1+\ii t}(\rho_B^{-\ii t}\otimes\one_R).
\end{equation}
Evaluate imaginary powers on occupied supports. The second equality
follows by the Schmidt decomposition across \(L:BR\).
This function is invariant under product isometries and multiplicative
under independent tensor products. For every pure ancillary pair
without external reference it equals one since the Schmidt phases
cancel, regardless of the spectrum.

\begin{lemma}\label{lem:lip}
For unit vectors in a common padded space,
\[
 |F_v(t)-F_{v'}(t)|\le 2\sqrt{2(1+4t^2)}\,\|v-v'\|.
\]
\end{lemma}
\begin{proof}
Write \(X\) for the coefficient matrix across one lab versus
the remaining systems. Acting by its marginal power gives matrix
\((XX^*)^{\ii t}X\), the upper-right block of
\[
 f_t\begin{pmatrix}0&X\\X^*&0\end{pmatrix},\qquad
 f_t(s)=s|s|^{2\ii t}\quad(s\ne0),\qquad f_t(0)=0 .
\]
This follows from singular value decomposition. The scalar Lipschitz
constant is at most \(\sqrt{1+4t^2}\) by differentiation on the
two half-lines and the triangle inequality across zero. For
self-adjoint \(D,E\), expanding in their eigenbases gives
\[
 \|f_t(D)-f_t(E)\|_{\hs}^2
 =\sum_{i,j}|f_t(d_i)-f_t(e_j)|^2|\langle i|j\rangle|^2
 \le(1+4t^2)\|D-E\|_{\hs}^2 .
\]
The dilation costs \(\sqrt2\) in norm. Write \eqref{eq:invariant}
as the inner product of the unit vectors obtained by applying the
respective \(-\ii t\) powers on \(L\) and \(B\), and telescope.
\end{proof}

\subsection{Entropy of a path with signed endpoint loops}
Let \(m\ge2\), \(B=\C^m\), \(H\) the adjacency matrix of the
path \(1,\ldots,m\), \(P_j=\ket j\bra j\). For
\(a,b\in\{-1,0,1\}\) define
\begin{equation}\label{eq:state}
 \begin{split}
 D_{ab}&=\one+\tfrac14(H+aP_1+bP_m),\\
 \rho_{WBR}&=\frac{1}{4m}\sum_{a,b=\pm1}
    \ket a\bra a_W\otimes D_{ab}\otimes\ket b\bra b_R .
 \end{split}
\end{equation}
All spectra lie in \([1/2,3/2]\) by absolute row sums. The four
traces sum to \(4m\). Individual signs need not be equiprobable.
Purify on \(A\) by retaining both block labels and a purifying
copy for the positive square roots. Alice holds \(AW\), Bob holds
\(B\), and \(R\) stays inaccessible. Send \(W\) to Bob.
Write \(v_{\rm in},v_{\rm out}\) for this vector with the two
ownerships.

For \(f(D)=D\ln D\), the four entropy terms give
\begin{equation}\label{eq:entropy}
 (\ln2)I(W:R\mid B)=\frac1m\tr\bigl(
 \E_{a,b} f(D_{ab})-\E_a f(D_{a0})-\E_b f(D_{0b})+f(D_{00})\bigr).
\end{equation}
These are algebraic averages over uniform signs. The normalizations
of the blocks are \(4m,2m,2m,m\), respectively, so all scalar
logarithms cancel. Expand
\[
 (1+x)\ln(1+x)=x+\sum_{j\ge2}\frac{(-1)^j x^j}{j(j-1)}
\]
at \(x=D-\one\) of norm at most \(1/2\). In a surviving trace
word both endpoint loops occur. A closed walk visiting them needs
at least \(2(m-1)\) path steps and two loops. All degrees below
\(2m\) vanish. Moreover both loop counts must be positive and
even by sign averaging. A closed walk on the underlying path uses
an even number of edges. All surviving coefficients and trace
weights are therefore nonnegative. Walking out and back with two
loops at each end gives a positive term at degree \(2m+2\).
Bounding each of the four normalized traces by its norm gives
\begin{equation}\label{eq:smallI}
 0<I(W:R\mid B)\le\frac4{\ln2}\sum_{j\ge2m}
           \frac{2^{-j}}{j(j-1)}\le\frac8{\ln2}\,4^{-m}.
\end{equation}

\subsection{A separated atom}
Multiplying \eqref{eq:invariant} by \(2^{\ii t}\) at entrance and
exit gives respectively
\begin{equation}\label{eq:atoms}
 \frac1{2m}\sum_{b=\pm1}\tr D_{0b}^{1+\ii t}D_{00}^{-\ii t},
 \qquad
 \frac1{4m}\sum_{a,b=\pm1}\tr D_{ab}^{1+\ii t}D_{a0}^{-\ii t}.
\end{equation}
The marginal pairs are \((BR,B)\) and \((WBR,WB)\).
These are characteristic functions of probability measures.
An eigenvector pair \(u,v\) with eigenvalues \(\lambda,\mu\)
contributes frequency \(\ln(\lambda/\mu)\) and positive weight
\(\lambda|\langle u,v\rangle|^2\) times the indicated prefactor.

The upper edge of the input frequencies is at most
\[
 \omega_0=\ln\frac{1+\frac12\cos(\pi/(2m+1))}
                    {1-\frac12\cos(\pi/(m+1))}.
\]
Indeed \(D_{0,-}\le D_{0,+}\) and \(D_{0,+}\) is a reflection
of \(D_{+,0}\), with \(+\) denoting 1. For \(D_{00}\) the sine
basis gives angles \(j\pi/(m+1)\). For \(D_{+,0}\) the vectors
\(\cos((l-1/2)\theta)\) at sites \(l\) satisfy the boundary
conditions \(v_0=v_1,\ v_{m+1}=0\) at the \(m\) distinct angles
\((2j-1)\pi/(2m+1)\). In both cases the eigenvalues are
\(1+\tfrac12\cos\theta\).

In the output use the flat unit vector \(u\) for \(D_{++}\)
at \(3/2\) and a minimum unit vector \(v\) for \(D_{+,0}\)
at \(\mu=1-\frac12\cos(2\pi/(2m+1))\). They give
\begin{equation}\label{eq:gap}
 \omega_*=\ln((3/2)/\mu),\qquad
 \omega_*-\omega_0=\frac{\pi^2}{24m^2}+O(m^{-3}).
\end{equation}
In fact with \(a=\pi/(2m+1)\), the numerator log difference
is \(a^2/6+O(a^4)\). The denominator log difference is
\(O(m^{-3})\), since \(\pi/(m+1)-2a=O(m^{-2})\) and the
derivative there is \(O(m^{-1})\). The unnormalized last cosine
coordinate has modulus \(\sin(2a)\) and the norm is at most
\(\sqrt m\). From \(D_{++}-D_{+,0}=P_m/4\),
\[
 |\langle u,v\rangle|=\frac{|v_m|}{4\sqrt m(3/2-\mu)}
                 \gtrsim m^{-2}.
\]
Hence the mass at \(\omega_*\) is at least \(c'm^{-5}\).

Normalize \(k(t)=c(\sin(t/4)/(t/4))^4\) as a probability density,
using the continuous value at zero. Its characteristic function
is nonnegative, supported on \([-1,1]\), and one at zero, by
Fourier inversion of the fourfold convolution of the uniform law
on \([-1/4,1/4]\). Also \(\int |t|k(t)\dd t<\infty\).
Choose \(T=K m^2\) so \(T(\omega_*-\omega_0)>1\) for all large
\(m\). Integrate each expression in \eqref{eq:atoms} against
\(\ee^{-\ii t\omega_*}k(t/T)\dd t/T\). The input integral vanishes.
The output integral is at least the separated mass, since every
other contribution is nonnegative. Thus
\[
 c'm^{-5}\le\int |F_{v_{\rm out}}(t)-F_{v_{\rm in}}(t)|
                                      k(t/T)\dd t/T .
\]

After purification a zero-message strategy consists of product
isometries with an independent pure pair. Compare its output with
the target tensored with any fixed pure environment pair. By
invariance and Lemma~\ref{lem:lip} the last integral is at most
\(2\sqrt2(1+2T\int |s|k(s)\dd s)\) times the vector error.
The error is therefore at least \(c_8m^{-7}\). Even if one
discards environments, purified distance \(\eta\) from a pure
target allows a global comparison within \(\sqrt2\eta\), by
projecting onto the target and normalizing the environment vector.
This is covered by the same argument.

Take \(m=\lfloor(c_8/(2\delta))^{1/7}\rfloor\) for small
\(\delta\). The example requires error larger than \(\delta\).
Together with \eqref{eq:smallI} this proves the upper bound in
\eqref{eq:threshold} and finishes Theorem~\ref{thm:zero}.
At \(\delta_m=c_8m^{-7}/2\), even
\(\delta_m^{-p}\sqrt{CI}\to0\) for every fixed \(p\), whereas
any positive communication costs at least one qubit. Thus an
arbitrary polynomial in inverse accuracy cannot turn the
fixed-accuracy multiplicative bound into a uniform one.
The endpoint registers in \eqref{eq:state} are classical in the
displayed marginal. Alice also holds a quantum purification,
outside the safe classical specification of \eqref{eq:safe}.

\section{Uniform simulation and product sources}\label{sec:uniform}

\subsection{One circuit for a convex set}
Fix the prescribed protocol, with isometry \(V\) including
initialization of its fixed workspace. Let \(\PP\) be a compact
convex set of input density matrices, with \(I_*=\sup_{\rho\in\PP}
I_\rho\). For a simulator \(S\) include the initialization of its
resources in \(S\) and write \(V_S\) for the target padded with
the corresponding ideal factors. Its squared vector error on
every purification of \(\rho\) is
\begin{equation}\label{eq:affine}
 e_S(\rho)=\tr \rho(S-V_S)^*(S-V_S).
\end{equation}
This is continuous and affine. Apply the fixed-prior constructions
at tolerance \(\delta/2\) and use the common cost bound with
\(I_*\). For the zero-cost assertion require the sufficient
threshold at \(\delta/2\). A finite subcover of \(e_S<\delta^2\)
exists by compactness.

We state the separation step also for later use. For finitely
many continuous concave errors \(e_s\) on a compact convex set
with \(\min_s e_s(\rho)<b\) everywhere, their vector image
minus the nonnegative orthant is convex by concavity and closed
by compactness. It has positive distance from \([b,\infty)^k\),
since \(\max_\rho\min_s e_s(\rho)<b\). Strict separation gives
nonnegative weights, by the unbounded coordinate rays. Normalizing
gives probabilities \(p_s\) such that
\[
 \sup_\rho\sum_s p_s e_s(\rho)< b .
\]
This uses no compactness of the set of entangled protocols.

For \eqref{eq:affine} share \(\sum_s\sqrt{p_s}\ket{s,s}\) and
the product of all additional resources. Use the one actual input
and original workspace only in the selected circuit. Leave the
two labels unchanged. Arrange the ideal outputs on common slots,
including the same initial product of resources. The squared
vector distance equals the weighted sum by label orthogonality.
For a common schedule split messages into qubits and reserve both
directions at each position up to the largest cap, padding inactive
slots with blanks. This costs at most four times the maximal
log-dimension cost and preserves zero. This proves both uniform
bounds, since reducing \(\delta\) by a fixed factor changes \(L\)
by at most an absolute factor.

For a diagonal simplex this gives pointwise accuracy on the basis
pairs and accuracy on every copied law. For all densities on a
subspace it gives coherent accuracy on that subspace with arbitrary
reference. For safe targets these conclusions coincide on the
promised span. Indeed dephasing preserved labels commutes with
the circuit. At a pure cut each charge is
\(H(W\mid A)+H(W\mid B)\). Dephasing the conditioning side can
only increase each such entropy by data processing, and dephasing
the traced side has no effect. Thus the coherent supremum equals
the diagonal one. Alternatively, for the local bound
\eqref{eq:safe} apply diagonal minimax, make local copies of
the input labels, simulate on them, and erase the ideal returned
copies by controlled addition from the originals. Errors are
orthogonal across original labels. This gives coherent accuracy
on their span.

\subsection{Full product domain}\label{sec:full}
Here \(I_*=\sup_{\rho_{AB}}I_\rho\) over \emph{all} densities on
\(A\otimes B\), including entangled inputs. We show that local
simulation has uniform vector error at most
\begin{equation}\label{eq:full}
 4\sqrt{(\ln2) I_*}+\text{arbitrarily small slack}.
\end{equation}
For any pure \(\psi_{ABR}\) compare two equally likely experiments,
the original input, and replacement of \(A\) by \(\ket0\) with
the \(BR\) marginal unchanged. Use an inaccessible classical
label \(Z\), and purify with \(E\) including a copy of \(Z\).
Initially \(I(Z:B_{\rm lab}\mid R)=0\). Each receipt increases
it by
\[
 I(Z:M\mid B_{\rm lab}R)\le I(ZRE:M\mid B_{\rm lab})
\]
by the chain rule. Sending cannot increase it and local isometries
preserve the information of the lab. The charged input is the
mixture's density on \(AB\), purified by \(ZRE\). At the output
\(Z\) is independent of \(R\), so \(I(Z:B'R)\le I_*\).

With unsquared fidelity \(F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1\)
write \(d_B^2=2-2F\). Polar decomposition identifies \(d_B\)
with the least vector distance between padded purifications,
giving its triangle inequality and contraction under partial
trace. The relative entropy in nats satisfies
\[
 D_{\rm nat}(\rho\Vert\sigma)
 \ge -2\ln\tr\sqrt\rho\sqrt\sigma\ge -2\ln F\ge d_B^2 .
\]
For the first inequality apply Jensen to the ratios
\(\sqrt{q_j/p_i}\) with probabilities
\(p_i|\langle i|j\rangle|^2\) in the two eigenbases. Infinite
divergence is harmless. The two relative entropies of the output
marginals on \(B'R\) to their mixture average to at most
\((\ln2)I_*\). Their mutual Bures distance is therefore at most
\(2\sqrt{(\ln2)I_*}\) by the triangle inequality and
Cauchy--Schwarz.

Put \(V_0\ket b=V\ket{0,b}\). Purifications of these marginals
are \(V\psi\) and \((\one_A\otimes V_0)\psi\), retaining the
original \(A\) on the purifying side of the latter. The maximum of
\[
 \Re\tr\rho_{AB}(\one_A\otimes V_0)^*(K\otimes\one_{B'})V
\]
over contractions \(K:A'\to A\otimes A'_0\), with \(A'_0\)
the Alice output of \(V_0\), equals their fidelity by polar
decomposition. This expression is affine in the input and
real-linear in \(K\). Finite-dimensional minimax on the compact
convex density and contraction sets gives one contraction meeting
the overlap lower bound for every input. Equivalently apply the
finite-cover separation above to one minus the overlap at arbitrary
strict slack and pass to a convergent subsequence of contractions.
Dilate \(K\) by its defect into a unitary with padded target.
This one local unitary takes \(V\) within operator norm
\(2\sqrt{(\ln2)I_*}\) of \(\one_A\otimes V_0\).

Interchange the parties on \(V_0\), now fixing \(B\). The inputs
with \(A=0\) are all allowed. The second unitary acts on \(B'\)
alone and leaves the exposed \(A\) untouched. Their product takes
\(V\) within \(4\sqrt{(\ln2)I_*}\) of the identity on \(AB\)
tensored with \(V\ket{0,0}\). Absorb the original workspace,
supply this fixed pair by the cyclic construction of
Section~\ref{sec:classical} and undo both local unitaries.
This proves \eqref{eq:full}.

If \(I_*\le c_0\delta^2\) use \eqref{eq:full} with small \(c_0\).
Otherwise \(\delta^{-1}\sqrt{CI_*L}\gtrsim L\) for \(C\ge L\)
and is \(\gtrsim C\) for \(C<L\). Thus \eqref{eq:firstpower}
gives the uniform bound
\begin{equation}\label{eq:uniform}
 O\bigl(\min\{C,\delta^{-1}\sqrt{CI_*L}\}\bigr).
\end{equation}
A safe protocol on a rectangle can use the supremum over diagonal
laws. A nonrectangular promise need not contain the replacement
inputs used above.

\subsection{An unsafe target and a fixed product density}
For pointwise classical output simulation one may always keep
extra input copies, as in \cite[Proposition~9]{LT}. Indeed, on
a copied law tracing out the new copies recovers the old cut
marginal, and extra local conditioning registers only decrease
the two conditional entropies. Apply the safe result and discard
these records for output tests. The records matter for coherence.

\begin{example}\label{ex:switch}
Alice has an \(r\)-qubit switch and \(k\) data qubits. Controlled
on the projector onto the uniform superposition of switch basis
states, swap the data into a blank message, and always send the
message. On every diagonal law the active probability is
\(p=2^{-r}\). The message entropy is at most \(h_2(p)+pk\),
where \(h_2\) is binary entropy, since the two retained switch
subspaces are orthogonal. Thus \(I_\mu\le2(h_2(p)+pk)\).
On the coherent uniform switch the full \(k\)-qubit transfer is
active. Uniform basis data and Section~\ref{sec:flag} force
\(2^{2q-k}\ge1-\delta\) for a coherent simulator. Letting \(r=k\)
shows why a diagonal supremum need not control this target.
\end{example}

At a fixed product input density purify independently as
\(\alpha_{AR_A}\beta_{BR_B}\).
Initially the two cross informations vanish. The chain-rule
argument for receipts gives
\[
 I(R_A:B'R_B)\le I,\qquad I(R_B:A'R_A)\le I .
\]
Each indicated marginal is within Bures distance
\(a=\sqrt{(\ln2)I}\) of its product. By a local purification
isometry Alice can expose \(A\), taking the output within \(a\)
of \(\alpha_{AR_A}\otimes\chi_{E B'R_B}\), where \(\chi\)
purifies the true \(B'R_B\) marginal. Let \(\sigma_E\) be the
actual \(E\) marginal after her isometry. The second product
estimate followed by this isometry and tracing \(A,R_A\)
puts the actual \(ER_B\) within \(a\) of
\(\sigma_E\otimes\rho_{R_B}\). Replacing the state by the first
ideal purification costs at most another \(a\). Bob can therefore
expose \(B\) from \(B'\) within \(2a\) of the desired purification,
leaving a fixed shared purification of \(\sigma_E\). Reverse with
the cyclic catalysts. The local error is at most \(3a\) plus
arbitrary slack. The same cost split proves \eqref{eq:uniform}
with the actual \(I\) at this source.

Finally for any correlated safe classical law,
\eqref{eq:safe} and \eqref{eq:firstpower} imply the additive-free
bound
\[
 O\bigl(\min\{C,\delta^{-2}\ln(2/\delta)\sqrt{CIL}\}\bigr).
\]
Above the local threshold the coefficient
\(\delta^{-2}\ln(2/\delta)\sqrt I\) is bounded below by a
positive constant, so the same two cases absorb the additive
term. This finishes Theorem~\ref{thm:compression}.

\section{Independent coordinates}\label{sec:sum}

\subsection{Embedding with two orders of the chain rule}
Let the input states \(\rho_i^{A_iB_i}\) have independent
purifications on \(R_i\), allowing different tasks. Purify the
block protocol. In the one-copy embedding at position \(j\),
pre-share the other purified sources and the original entanglement
independently of the actual input. Each dummy input register goes
to its intended lab. Give the dummy purifiers \(R_{<j}\) to Bob
and \(R_{>j}\) to Alice, leaving them idle. Only \(R_j\) is
inaccessible. Run the original schedule at cost \(D\) and keep
the \(j\)-th outputs for the test. This iterates Touchette's
construction \cite[Lemma~4]{Tou}.

At every cut the pure vector is the original block vector with
dummy purifiers reassigned. For a message \(M\) from Alice,
and for one from Bob respectively, the chain rules are
\begin{align*}
 \sum_j I(M:R_j\mid B R_{<j})&=I(M:R^n\mid B),\\
 \sum_j I(M:R_j\mid A R_{>j})&=I(M:R^n\mid A).
\end{align*}
Only the appropriate direction is used at each cut. Thus the
embedded information costs satisfy
\begin{equation}\label{eq:chain}
 \sum_j I_j=I_{\rm block}\le2D .
\end{equation}
Revealing dummy classical values to both sides would change the
conditioning in this identity.

For identical tasks choose \(j\) uniformly by paired coherent
labels before compression, with the corresponding dummy states
and padded work. Leave both labels unchanged. Tracing out the
sender's label removes cross terms, and the receiver retains its
own flag. Conditional mutual information in this direct sum is
the exact average. The resulting protocol has cost \(D\),
information at most \(2D/n\) and error at most \(\epsilon\).
Classical failure averages exactly, while quantum marginal errors
use convexity of trace norm. This avoids needing a single
coordinate that simultaneously meets both averages.

\subsection{Relaxation and worst-case inputs}
Compress at \(\delta=\alpha/4\). For a classical relation dephase
the reference copy for the test. For a quantum source trace out
unwanted systems. Either operation increases the original error
by at most the vector tolerance. Let \(t_\alpha>0\) denote the
sufficient local threshold at that tolerance. If \(2D/n\le t_\alpha\)
we have a local protocol. In every case Theorem~\ref{thm:compression}
gives cost at most
\begin{equation}\label{eq:compressed}
 K_\alpha\sqrt{D(2D/n)} .
\end{equation}
If \(D=0\) the embedding itself is local. For a classical relation
one may copy the real input labels safely before applying the
local estimate, so \(t_\alpha\gtrsim\alpha^4/\ln^2(2/\alpha)\)
is available. For a fixed product source one may take
\(t_\alpha\gtrsim\alpha^2\).

For worst-case relations apply the procedure separately to every
one-copy law on the promise using its independent powers.
The failure of a fixed implementation is continuous affine in
the tested law. The strict slack below \(\epsilon+\alpha\)
gives a finite subcover and the separation argument of
Section~\ref{sec:uniform} gives a mixture valid on every input.
Padding costs at most a factor four and preserves zero.

For a fixed channel implementation let \(E_S(\rho)\) be the half
trace distance from the ideal output on a purification of \(\rho\).
It is independent of that purification and continuous by the
canonical square-root purification. It is concave in \(\rho\).
Indeed purify a mixture with an orthogonal flag in the reference.
Dephasing that flag gives the average distance, a lower bound
for the original distance. A half-diamond block guarantee supplies
the stated average marginal guarantee on every identical product
by partial trace. The finite-cover argument applies to the concave
\(E_S\), and mixing implementations gives actual error at most
the weighted mean. Maximizing over purified inputs yields half
diamond distance. To see the last identity, for a difference of
channels replace an arbitrary trace-norm unit input \(X\) with
the Hermitian block matrix having off-diagonal blocks \(X/2,X^*/2\)
on an extra reference qubit. This preserves both trace norms.
Split into positive and negative parts and then purify, using
trace-norm contraction on tracing out the extra reference.
The converse follows by testing pure states. In particular a
uniform bound on average marginal error on identical purified
powers already suffices for this argument.

Consequently \(Q>0\) forces \(D> n t_\alpha/2\), and
\(Q\lesssim_\alpha D/\sqrt n\) always. This proves
\eqref{eq:ds}. For a worst-case unique answer pair and fixed
\(0<\epsilon<1/2\), choose \(\alpha\) with
\(\epsilon+\alpha<1/2\). Repeat the resulting \emph{one-copy}
protocol independently on the same input an odd number \(r\)
of times. Each party gives the most frequent local answer with
fixed tie rules. A strict majority of jointly correct runs suffices.
The failure probability is at most
\(\exp(-2r(1/2-\epsilon-\alpha)^2)\) by the Bernoulli tail bound.
Choose \(r\) depending only on \(\epsilon\) to bring this below
\(\epsilon\). This preserves zero and compares the one-copy
costs by a constant factor. Average block accuracy need not
control the failure of any particular coordinate on repetition.

\subsection{Different tasks and two qualifications}
With separate marginal guarantees each embedding has the specified
accuracy. A positive \(Q_i\) implies \(I_i>t_\alpha\), and
\(Q_i^2\lesssim_\alpha D I_i\). Thus \eqref{eq:chain} bounds the
positive count by \(2D/t_\alpha\) and the sum of the squares
by \(O_\alpha(D^2)\). For worst-case relations choose a hard
law for each positive coordinate. If every law admitted cost
strictly below \(Q_i/4\) at \(\epsilon+\alpha/2\), a finite
subcover at \(\epsilon+\alpha\) and the padded mixture would
beat \(Q_i\). Finite selection preserves the strict cost inequality.
Use a contrary law for each positive task and any law for each
other task. Their product and the fixed-source result with half
the slack give \eqref{eq:hetero}. This completes
Theorem~\ref{thm:ds}.

Two examples show the roles of independence and error relaxation.
If all coordinates carry the very same uniform Alice bit and Bob
must output it, one transmission solves every coordinate exactly.
One copy requires communication at every error below \(1/2\).
For independent copies let \(n\ge2\) and take a bit with probability
\(p=1/3+1/(4n)\) of one. Bob has no input and must report it.
No signalling gives local error at least \(p\), so the one-copy
cost at \(1/3\) is one. Send one uniformly selected bit and guess
zero elsewhere. Each marginal error is
\[
 (1-1/n)p=1/3-1/(12n)-1/(4n^2)<1/3 .
\]
This rules out a uniform same-error claim for distributional
marginal tests as the law varies with \(n\). For general relations
even a bitwise majority of valid strings may be invalid, as for
\(100,010,001\).

\subsection{An additional uniform embedding}
Suppose a worst-case block relation has the individual error
guarantee on every vector. For every choice of dummy law the
uncompressed embedding remains valid on every actual input.
For block diamond error this also holds for every dummy state,
by fixing that state and tracing out its outputs. Each fixed
embedding has continuous concave information payoff in the
tested density, by the two conditional entropies of affine cut
states. For classical data use the safe copy, testing diagonal
laws. For each prior there is an embedding from that prior with
payoff at most \(2D/n\). Applying the same finite-cover argument
to information at \(2D/n+\eta\) gives a single embedding of
information supremum at most that quantity for every \(\eta>0\).
The paired labels give exact averaging of the charges. All
branches share the original schedule, hence cost stays \(D\)
and the individual error guarantee persists. On a full rectangle
or full channel space \eqref{eq:full} now gives the count bound
\(D\gtrsim\alpha^2 n\) when \(Q>0\).

For total Boolean functions with individual worst-case error
\(1/3\), there is a further consequence conditional on
\cite[Definition~4.2 and Corollary~5.8]{BGKMT}. Write
\(Q=Q^*_{1/3}(f)\) here. The preceding embedding bounds their
half-normalized prior-free information by \(D/n\) in the infimum.
Their inequality gives \(Q\le2^{O(1+D/n)}\).
Invert for large \(Q\), and for bounded positive \(Q\) use
\eqref{eq:ds} at the same error by the one-copy amplification.
This yields \(D=\Omega(n\log_2(1+Q))\) under the individual
guarantee.

\section{Consequences and limits}\label{sec:cons}

\subsection{Information bounds and redistribution}
Let \(Q>0\) be the one-copy cost for a relation or a fixed-source
task after relaxing the error by \(\delta\), with the relaxed
error below one. For any protocol satisfying the stricter guarantee
at cost \(C>0\), Theorems~\ref{thm:compression} and \ref{thm:zero}
imply at the same law
\[
 I\ge\max\{t_\delta,\ c_\delta Q^2/C\},\qquad
 t_\delta=\exp(-A'\delta^{-1}\sqrt{\ln(2/\delta)}).
\]
Use accuracy \(\delta/2\) to leave strict slack and enlarge \(A'\)
accordingly. Otherwise the task would be local, or compression
would beat \(Q\). For worst-case guarantees use \(I_*\) of this
same protocol and the uniform construction. On the full product
domain \eqref{eq:uniform} also gives
\(I_*\gtrsim\delta^2 Q^2/(CL)\) for coherent simulation with
this relaxation. These bounds retain the original \(C\).

To redistribute a fixed pure state from \(AW:B\) to \(A:BW\)
with reference \(R\), take the single wire \(W\). The parameters
are precisely \(\log_2\dim W\) and \(I(W:R\mid B)\).
The local theorem synthesizes the complete purification at small
positive information. More generally any prescribed interactive
isometry acting on a fixed bipartite source gives a synthesis
bound by the same construction.

\subsection{Local tests and several laboratories}
For a classical relation under a joint law, suppose a safe
protocol gains success \(g>0\) over the supremum of local
entangled strategies. Using \eqref{eq:safe} at tolerance \(g/2\)
gives \(I=\Omega(g^4/\ln^2(2/g))\), independently of the answer
alphabets. A local entangled strategy gives a nonsignalling
distribution by partial trace. The converse fails even on uniform
bits \(x,y\). Taking a uniform pair of answers subject to
\(a\oplus b=xy\) has uniform local marginals and succeeds with
certainty. For local quantum answers let \(u_x,v_y\) result from
applying the respective signed binary contractions to a shared
purification. Their norms are at most one. The bias is at most
\[
 (\|v_0+v_1\|+\|v_0-v_1\|)/4\le1/\sqrt2
\]
by Cauchy--Schwarz and the parallelogram identity.

Across a fixed bipartition give free operations inside the two
groups. All crossing wires form a two-party protocol, conditioning
on the full receiving group. In particular \eqref{eq:ds} bounds
crossing traffic for the grouped task. Nonnegative cut weights
with total weight at most one on each edge allow these lower
bounds to be summed, by exchanging the edge and cut sums.

Conditioning only on each individual receiver can lose all the
information. Alice retains a uniform bit \(x\) with a purifying
copy and a coherent fair bit \(r\). She sends a copy of \(r\)
to Bob and a copy of \(r\oplus x\) to Charlie. Tracing Alice's
records makes each wire independent of the reference with its own
receiver initially blank. Together Bob and Charlie recover \(x\)
exactly, while without communication their joint state is independent
of \(x\) by no signalling from Alice. Their success would be at
most \(1/2\). The grouped second receipt conditions on the first
and has positive charge.

\subsection{A conditional probability bound}
Let a finite two-party classical-question game under joint law
\(\mu\) have optimal local entangled success in supremum
\(1-g<1\), and \(B_0=\max\{1,\log_2(|Z_A||Z_B|)\}\).
The following implication uses a parallel repetition theorem
as an external premise. For \(0<s<g\), a threshold theorem of
OpenAI \cite[Theorem~1.1]{OAI} gives a universal exponent of
order \(s^5 n/B_0\) for local strategies. We use Jain's version
for the dependence on \(g\) and the endpoint \(s=g\).

\begin{corollary}[Conditional on Jain's threshold bound]\label{cor:threshold}
Assume \cite[Corollary~5.2, eq.~(50)]{Jain}. For \(n\ge1\),
\(0<s\le g\), any prescribed protocol of cost \(D\) on independent
copies, with \(N_{\rm win}\) denoting its number of wins, satisfies
\begin{equation}\label{eq:prob}
 \Pr[N_{\rm win}\ge\lceil(1-g+s)n\rceil]
 \le\min\{1,4^D\exp(-c s^5 n/(g^2 B_0))\}
\end{equation}
for an absolute \(c>0\). In particular the all-win exponent
before the communication factor is of order \(g^3n/B_0\).
\end{corollary}
\begin{proof}
For each original dimension-\(d\) message use a fresh pair
\(\Phi_d\). The sender measures the message and its half of the
pair in a maximally entangled basis containing \(\Phi_d\), keeping
the outcome in a private orthogonal record. The receiver always
proceeds as on the identity outcome. This uses no messages.
On that outcome the identity
\[
 (\bra{\Phi_d}_{12}\otimes\one_3)
          (\ket v_1\otimes\ket{\Phi_d}_{23})=\ket v_3/d
\]
holds by expansion in the basis and tensors with every spectator.
The joint identity branch has exactly the original state times
\(\prod_i d_i^{-1}=2^{-D}\) in amplitude, irrespective of direction.
No party has to test joint success. Other recorded branches add
nonnegative probabilities, so the local strategy has event
probability at least \(4^{-D}\) times the original one.
Use the cited threshold theorem on the local strategy and then
\(s=g\) for all wins. Matching each original dimension preserves
the exact factor even for nonintegral log-dimension costs.
\end{proof}

The factor in this comparison is sharp. For independent uniform
\(k\)-bit strings at Alice, Bob's optimal probability of naming
the entire vector without communication is \(2^{-kn}\) by no
signalling. For even \(k\), dense coding sends it perfectly at
cost \(kn/2\), encoding two bits by the four Pauli actions on
one shared Bell pair and decoding by a Bell measurement.
Also a common fair coin can make all success indicators identical,
by sending all true bits or all their complements. Marginal bounds
alone cannot force exponential decay. The comparison
\eqref{eq:prob} becomes vacuous at large \(D\) regardless of
one-copy complexity. Conditional on \cite[Corollary~3]{ChenDS} (invoked at half the
fraction, since splitting each wire costs at most twice the present
log-dimension cost), a universal exponential bound below a fixed
fraction of \(nQ^*_{1/3}(f)\) already fails for total Boolean
functions with Bob answering.

\subsection{Open questions}
It remains open whether a single coherent simulation can attain
the log-free term \(\delta^{-1}\sqrt{CI}\) with a suitable additive
allowance, for example at cost \(O(L+\delta^{-1}\sqrt{CI})\). The estimate of total weight
in Section~\ref{sec:leaf} controls insertion and removal of one
stationary vector. To use the time variation of
Section~\ref{sec:pulse} one would also need to control transport
and boundary preparation at every intermediate position of the
variable-length paths, including their loops.
The optimal scale between the two stretched exponentials in
\eqref{eq:threshold} is open. The one-wire example rules out a
polynomial scale for arbitrary sources. A general exponential
success bound at the smaller communication scale of \eqref{eq:ds}
also remains open here.

\subsection*{Use of generative AI}
The author used generative AI for mathematical exploration,
proof checking and writing, and takes responsibility for this paper.


\begin{thebibliography}{99}
\raggedright

\bibitem{ABHJNT}
A. Anshu, S. Bab Hadiashar, R. Jain, A. Nayak and D. Touchette,
\emph{One-shot quantum state redistribution and quantum Markov
chains}, \arxiv{2104.08753v2}.

\bibitem{AGHY}
A. Anshu, A. Garg, A. W. Harrow and P. Yao,
\emph{Expected communication cost of distributed quantum tasks},
\arxiv{1605.04601v3}.

\bibitem{AJMSY}
A. Anshu, R. Jain, P. Mukhopadhyay, A. Shayeghi and P. Yao,
\emph{New one shot quantum protocols with application to communication
complexity}, \arxiv{1404.1366}.

\bibitem{ATYY}
A. Anshu, D. Touchette, P. Yao and N. Yu,
\emph{Exponential separation of quantum communication and classical
information}, \arxiv{1611.08946}.

\bibitem{BBCR}
B. Barak, M. Braverman, X. Chen and A. Rao,
\href{https://people.seas.harvard.edu/~madhusudan/courses/Spring2016/papers/BBCR.pdf}
{\emph{How to compress interactive communication}},
SIAM J. Comput. \textbf{42} (2013), 1327--1363.

\bibitem{BJY}
A. Belovs, S. Jeffery and D. Yolcu,
\emph{Taming quantum time complexity}, \arxiv{2311.15873v3}.

\bibitem{BGKMT}
M. Braverman, A. Garg, Y. K. Ko, J. Mao and D. Touchette,
\emph{Near-optimal bounds on bounded-round quantum communication
complexity of disjointness}, \arxiv{1505.03110v1}.

\bibitem{BR}
M. Braverman and A. Rao, \emph{Information equals amortized
communication}, \arxiv{1106.3595}.

\bibitem{CW}
M. Can and M. M. Wilde, \emph{Eigenvalue counts and the limits of
ordinary Petz recovery}, \hexagon{2612.03571v1}.

\bibitem{ChenFlow}
S. Chen, \emph{One-shot quantum interactive compression and state
redistribution via analytic modular flows}, December 21, 2026,
\hexagon{2612.05391v1}, \zenodo{25482028},
\href{https://github.com/shiwei-math/bounded-round-quantum-interactive-compression}
{source repository}.

\bibitem{ChenDS}
S. Chen, \emph{Fixed-function quantum direct sum fails for total
Boolean functions}, December 21, 2026,
\hexagon{2612.05270v1}, \zenodo{25472430},
\href{https://github.com/shiwei-math/quantum-fixed-function-direct-sum-total-boolean}
{source repository}.

\bibitem{DDPT}
L. Desruisseaux, S. Ducharme, G. Padda and D. Touchette,
\emph{Asymptotic compression of interactive quantum communication
using type-constrained de Finetti reduction}, \arxiv{2606.24746}.

\bibitem{DSV}
I. Dinur, D. Steurer and T. Vidick,
\emph{A parallel repetition theorem for entangled projection games},
\arxiv{1310.4113v2}.

\bibitem{FR}
O. Fawzi and R. Renner, \emph{Quantum conditional mutual information
and approximate Markov chains}, \arxiv{1410.0664v3}.

\bibitem{GYZ}
M. Gao, P. Yao and Y. Zhou, \emph{An almost tight compression for
interactive communication}, \arxiv{2612.20520}, \hexagon{2612.02304v1}.

\bibitem{Jain}
R. Jain, \emph{Parallel repetition for entangled games via
conditional relative entropy}, \arxiv{2610.21410v1}.

\bibitem{JRSa}
R. Jain, J. Radhakrishnan and P. Sen,
\href{https://www.comp.nus.edu.sg/~rahul/allfiles/entangred.pdf}
{\emph{Prior entanglement, message compression and privacy in quantum
communication}}, author manuscript.

\bibitem{JRSb}
R. Jain, J. Radhakrishnan and P. Sen, \emph{Optimal direct sum
and privacy trade-off results for quantum and classical communication
complexity}, full version, \arxiv{0807.1267v1}.

\bibitem{LT}
M. Lauri\`ere and D. Touchette, \emph{The flow of information in
interactive quantum protocols: the cost of forgetting},
\arxiv{1701.02062}.

\bibitem{NRV}
A. Naor, O. Regev and T. Vidick, \emph{Efficient rounding for
the noncommutative Grothendieck inequality}, Theory Comput.
\textbf{10} (2014), 257--295, \arxiv{1210.7656v2}.

\bibitem{OAI}
OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Threshold-parallel-repetition-for-finite-dimensional-entangled-games-September-25-2026/paper.pdf}
{\emph{Threshold parallel repetition for finite-dimensional entangled
games}}, September 25, 2026.

\bibitem{RV}
O. Regev and T. Vidick, \emph{Quantum XOR games}, \arxiv{1207.4939v1}.

\bibitem{Song}
Z. Song, \emph{Parallel repetition for entangled games with gap
exponent three}, \href{https://eccc.weizmann.ac.il/report/2026/199/}
{ECCC TR26-199} (2026), also
\href{https://www.preprints.org/manuscript/202608.0830}{Preprints.org
202608.0830}.

\bibitem{Tou}
D. Touchette, \emph{Quantum information complexity and amortized
communication}, \arxiv{1404.3733}.

\bibitem{Withdrawn}
D. Touchette, \emph{Direct sum theorem for bounded round quantum
communication complexity}, \arxiv{1409.4391v2}, withdrawn
December 31, 2020.

\bibitem{vDH}
W. van Dam and P. Hayden, \emph{Embezzling entangled quantum states},
\arxiv{quant-ph/0201041v1}.

\bibitem{YZ}
P. Yao and Y. Zhou, \emph{Information potential: a variational
approach to quantum information complexity}, \arxiv{2609.39328v2}.

\end{thebibliography}
\end{document}